\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz-cd}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=magenta!70!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{thmi}{Theorem}

\newtheorem{cori}[thmi]{Corollary}

\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}

\newcommand{\GG}{\mathbb{G}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\Mbar}{\overline{\mathcal{M}}}

\newcommand{\wt}[1]{\widetilde{#1}}
\newcommand{\git}{/\!\!/}

\DeclareMathOperator{\Alb}{Alb}

\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\chara}{char}
\DeclareMathOperator{\codim}{codim}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\PGL}{PGL}

\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Sing}{Sing}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\Sym}{Sym}

\title[Frobenius liftability for hypersurfaces and GIT quotients]{Global Frobenius liftability for multiprojective hypersurfaces and GIT quotients of $(\mathbb{P}^1)^n$}

\author{zihan xiang}

\date{December 10, 2026}

\begin{document}

\begin{abstract}
We classify Bott vanishing and global Frobenius liftability for smooth hypersurfaces of positive multidegree and dimension at least three in products of projective spaces. In every characteristic, Bott vanishing holds precisely for hyperplanes and for the split projective bundles arising from divisors of bidegree $(a,1)$ in $\mathbb P^1\times\mathbb P^m$. In positive characteristic these are also exactly the Frobenius liftable hypersurfaces. We also classify Frobenius liftability for smooth $\mathrm{PGL}_2$-GIT quotients of $(\mathbb P^1)^n$ without strictly semistable points: such a quotient is liftable if and only if it is toric. The proofs combine explicit cohomological obstructions with canonical lifting and descent results of Achinger, Witaszek, and Zdanowicz. For the quotients, compatible exceptional divisors and a covering family of rational normal curves give a short obstruction to liftability of a common blow-up model. These classifications verify the corresponding cases of the Frobenius liftability conjecture and yield cases of the Occhetta--Wi\'sniewski conjecture in characteristic zero.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

This paper classifies global Frobenius liftability for two families: smooth hypersurfaces of positive multidegree in products of projective spaces, and smooth configuration quotients $(\PP^1)^n\git\PGL_2$ without strictly semistable points. In both families, the liftable members are exactly the toric varieties. For hypersurfaces, Bott vanishing already gives the classification. For the quotients, we use compatibility of exceptional divisors with Frobenius liftings and an intersection calculation on a blow-up of projective space.

Let $k$ be a perfect field of characteristic $p>0$. A $k$-scheme $X$ is \emph{globally $F$-liftable} if it has a flat lifting $\wt X$ to $W_2(k)$ together with a morphism $\wt F_X:\wt X\to\wt X$ over the Witt Frobenius that reduces to the absolute Frobenius of $X$. Achinger, Witaszek, and Zdanowicz conjecture that every smooth projective $F$-liftable variety over an algebraically closed field admits a finite \'etale Galois cover whose Albanese morphism is a toric fibration \cite[Conjecture~1]{AWZ21}. In particular, a simply connected such variety is expected to be toric. Their results establish the conjecture for homogeneous spaces and for certain logarithmic pairs \cite{AWZ21}, for surfaces, and for Mori--Mukai Fano threefolds in sufficiently large characteristic \cite[Theorems~6.9, 7.2, and~7.7]{AWZ23}.

A smooth projective $F$-liftable variety satisfies \emph{Bott vanishing} \cite[Theorem~3]{BTLM97}:
\begin{equation}
\label{eq:bott-intro}
H^i(X,\Omega_X^j\otimes\cA)=0
\qquad (i>0,\ j\ge0,\ \cA\text{ ample}).
\end{equation}
Smooth projective toric varieties satisfy the same vanishing in every characteristic \cite{Fuj07}. Bott vanishing therefore provides an obstruction to $F$-liftability, but does not characterize it. For example, the degree-five del Pezzo surface satisfies Bott vanishing \cite[Theorem~2.1]{Tot20}, although it is not $F$-liftable \cite[Theorem~6.9]{AWZ23}. Torres proves Bott vanishing in characteristic zero for the entire family of smooth configuration quotients considered here \cite[Theorem~1.1]{Tor25}.

\subsection{Main results}

Our first classification applies to all strictly positive multidegrees.
\begin{thmi}[Multiprojective hypersurfaces]
\label{thm:hypersurfaces}
Let $k$ be an algebraically closed field of arbitrary characteristic $p \ge 0$, let $P = \PP^{m_1} \times \cdots \times \PP^{m_r}$ with $r \ge 1$, $m_i \ge 1$, and $M \coloneqq \sum_{i=1}^r m_i \ge 4$, and let $X \subset P$ be a smooth hypersurface of dimension $M-1 \ge 3$ and strictly positive multidegree $D = (d_1,\dots,d_r) \in \ZZ_{\ge 1}^r$. The following conditions are equivalent:
\begin{enumerate}[(1)]
\item $X$ satisfies Bott vanishing \eqref{eq:bott-intro};
\item $X$ is a toric variety;
\item (when $p>0$) $X$ is globally $F$-liftable over $W_2(k)$;
\item either
\begin{enumerate}[(a)]
\item $r = 1$ and $d_1 = 1$, so that $X \simeq \PP^{m_1 - 1}$; or
\item $r = 2$ and, up to exchanging the two factors, $P = \PP^1 \times \PP^m$ ($m \ge 3$) with bidegree $(d_1, 1)$, so that $X \simeq \PP_{\PP^1}(\cE)$ for a split rank-$m$ vector bundle $\cE$ on $\PP^1$ (a smooth projective toric scroll).
\end{enumerate}
\end{enumerate}
\end{thmi}

If some multidegree entries vanish, the hypersurface splits off the corresponding projective-space factors. Corollary~\ref{cor:zero-degrees} records the resulting classification, including the ordinary elliptic curve cases that can occur in the remaining low-dimensional factor.

For configuration quotients, fix $n\ge4$ and positive integer weights $d_1\ge\cdots\ge d_n$, with even sum $D=\sum_i d_i$ and $d_1<D/2$. We impose
\begin{equation}
\label{eq:no-sss}
\sum_{i\in I}d_i\ne D/2
\qquad\text{for every }I\subseteq\{1,\ldots,n\}.
\end{equation}
This condition excludes strictly semistable points. For the $\PGL_2$-linearized line bundle $\cL=\cO(d_1,\ldots,d_n)$, the quotient $Y_{\cL}=(\PP^1)^n\git_{\cL}\PGL_2$ is smooth and projective of dimension $n-3$. Proposition~\ref{prop:git-specZ} supplies the integral model used below.
\begin{thmi}[$\PGL_2$-GIT quotients of $(\PP^1)^n$]
\label{thm:quotients}
Let $k$ be an algebraically closed field of characteristic $p>0$.
\begin{enumerate}[(1)]
\item Let $n \ge 4$ and let $\cL = \cO_{(\PP^1_k)^n}(d_1,\dots,d_n)$ satisfy $d_1 \ge \cdots \ge d_n \ge 1$, $D = \sum_{i=1}^n d_i$ even, $d_1 < D/2$, and \eqref{eq:no-sss}. The quotient $Y_{\cL} = (\PP^1_k)^n \git_{\cL} \PGL_2$ is globally $F$-split, and the following conditions are equivalent:
\begin{enumerate}[(a)]
\item $Y_{\cL}$ is globally $F$-liftable over $W_2(k)$;
\item $Y_{\cL}$ is a toric variety;
\item $d_1 + d_2 > D/2$ (equivalently, $\codim_{(\PP^1_k)^n} X^{us}(\cL) = 1$, which holds automatically when $n=4$).
\end{enumerate}
\item For every $d \ge 2$, the blow-up $\Bl_{\{Q_0,\dots,Q_{d+1}\}}(\PP^d_k)$ of $\PP^d_k$ at $d+2$ points in general linear position is globally $F$-split in every characteristic $p \ge 2$, yet is not $F$-liftable in any characteristic $p \ge 2$.
\end{enumerate}
\end{thmi}

Combining Theorem~\ref{thm:hypersurfaces} with Kawakami--Totaro's implication from endomorphisms to Bott vanishing \cite[Theorem~C]{KT25} gives the following consequence.
\begin{cori}[Endomorphism rigidity in arbitrary characteristic]
\label{cor:endomorphisms}
Let $X \subset \PP^{m_1} \times \cdots \times \PP^{m_r}$ be a smooth hypersurface of dimension at least $3$ and multidegree $(d_1,\dots,d_r) \in \ZZ_{\ge 1}^r$ over an algebraically closed field $k$ of characteristic $p \ge 0$. If $X$ admits an int-amplified endomorphism whose degree is invertible in $k$ (recall that $f \colon X \to X$ is int-amplified if $f^*H - H$ is ample for some ample Cartier divisor $H$), then $X$ belongs to the toric list of Theorem~\ref{thm:hypersurfaces}(4).
\end{cori}

The Occhetta--Wi\'sniewski conjecture predicts that a smooth projective image of a complete toric variety in characteristic zero is toric \cite{OW02}. Applying the spreading-out and descent argument of \cite[Theorem~4.4.1]{AWZ21} to our classifications yields the next corollary. Its assertion about $\Mbar_{0,n}$ is included as a standard consequence of the known degree-five del Pezzo case and the forgetful morphisms.
\begin{cori}[Occhetta--Wi\'sniewski conjecture for multiprojective hypersurfaces and GIT quotients]
\label{cor:toric-images}
Let $K$ be an algebraically closed field of characteristic zero. None of the following smooth projective varieties over $K$ admits a surjective morphism from a complete toric variety:
\begin{enumerate}[(1)]
\item any smooth hypersurface $X \subset \PP^{m_1}_K \times \cdots \times \PP^{m_r}_K$ of dimension at least $3$ and multidegree $(d_1,\dots,d_r) \in \ZZ_{\ge 1}^r$ not appearing in Theorem~\ref{thm:hypersurfaces}(4);
\item any smooth GIT quotient $Y_{\cL,K} = (\PP^1_K)^n \git_{\cL} \PGL_{2,K}$ ($n \ge 5$) satisfying \eqref{eq:no-sss} with $d_1 + d_2 < D/2$; in particular, for every $k \ge 3$, Torres's simply connected, deformation-rigid, Bott-vanishing non-toric Fano $(2k-2)$-fold $X_{2k-2} = (\PP^1_K)^{2k+1} \git_{\cO(2,\dots,2)} \PGL_{2,K}$;
\item the moduli space $\Mbar_{0,n,K}$ for any $n \ge 5$.
\end{enumerate}
\end{cori}

\subsection{Relation to earlier work and proof strategy}

For ordinary projective hypersurfaces, the Frobenius liftability obstruction goes back to Buch--Thomsen--Lauritzen--Mehta and Achinger--Witaszek--Zdanowicz \cite[\S4.1]{BTLM97}\cite[Example~3.2.6]{AWZ21}; the Bott-vanishing classification is \cite[Proposition~3.2]{KT25}. Several three-dimensional Fano cases follow from the existing classifications \cite{AWZ23,Tot24}. The contribution of Theorem~\ref{thm:hypersurfaces} is a uniform classification for arbitrary products, positive multidegrees, and dimensions at least three, in all characteristics. Lemma~\ref{lem:ext-square} excludes all but the ordinary projective case and the products $\PP^1\times\PP^m$. Three cohomology calculations in Lemma~\ref{lem:p1-pm} treat the latter. The exterior-square sequence used in the proof does not require division by two.

Bunnett--Namanya \cite{BN26} use Bott vanishing of the ambient multiprojective space to study automorphism group schemes of hypersurfaces. Their conclusion concerns automorphisms, whereas Theorem~\ref{thm:hypersurfaces} classifies Bott vanishing of the hypersurface itself. The logarithmic hypersurface results of Kawakami--Sarkar--Witaszek \cite{KSW25} and the local complete-intersection results of Kawakami--Takamatsu \cite{KTa26} address different lifting problems.

The birational geometry of the configuration quotients is established by work on Chow and GIT quotients, wall crossing, and weighted pointed curves \cite{Kap93a,Kap93b,Tha96,DH98,Has03,CT20a,CT20b}. Torres identifies the toric chambers \cite[Lemma~6.5]{Tor25}. Ricci treats the relation with small Hassett spaces and contractions of $\Bl_{n-1}\PP^{n-3}$ over arbitrary algebraically closed fields \cite[Theorem~1.2 and \S4]{Ric26}. We use this existing geometry and give explicit integral charts for the particular blow-up model needed in our descent argument; these charts also verify the statements in characteristic two.

The lifting input for Theorem~\ref{thm:quotients} comes from the canonical lifting, descent, and exceptional-divisor compatibility results of \cite{AWZ23}. Corollary~\ref{cor:small-modification} is a short consequence of their Theorems~2.4, 2.7, and~2.10(a.iii), combined with extension of reflexive sheaves across codimension two. It transfers liftability between the non-toric chambers. On the common model $\Bl_{d+2}\PP^d$, compatibility of the exceptional divisors would produce an effective divisor with negative intersection against a covering family of rational normal curves. Proposition~\ref{prop:blowup-nonlift} makes this obstruction explicit. Thus our contribution in the quotient case is the liftability classification obtained by combining this obstruction with the established quotient geometry.

For completeness, Corollary~\ref{cor:pointed-curves} gives the non-liftability of $\Mbar_{0,n}$ for $n\ge5$. This follows directly from the known non-liftability of $\Mbar_{0,5}$ \cite[Theorem~6.9]{AWZ23} and descent along Knudsen's forgetful morphisms \cite{Knu83,Kee92}. We do not count it as an independent new classification.

\subsection*{Notation}

Varieties are integral separated schemes of finite type over a field. Unless a perfect field is explicitly specified, the ground field is algebraically closed. We use Grothendieck's quotient convention $\PP_S(\cE)=\Proj_S(\Sym^\bullet\cE)$ for projective bundles. A toric variety is normal and has an effective action of a split torus with a dense open orbit. The notation $F$-liftable always refers to a global lifting over $W_2(k)$.

\section{Canonical liftings and extension across codimension two}
\label{sec:prelim}

Throughout this section, $k$ is a perfect field of characteristic $p>0$. We recall canonical liftings and descent from \cite{Zda18,AWZ23}, then derive the codimension-two extension statement used for the configuration quotients.

Recall that an \emph{$F$-splitting} on a $k$-scheme $X$ is an $\cO_X$-linear retraction $\sigma \colon F_{X*}\cO_X \to \cO_X$ of $F_X^* \colon \cO_X \to F_{X*}\cO_X$ (so that $\sigma \circ F_X^* = \mathrm{id}_{\cO_X}$); see \cite[Chapter~I]{BK05}. Following \cite[Definition~2.3]{AWZ23}, the category $\mathbf{FSplit}$ has as objects pairs $(X, \sigma_X)$ consisting of a $k$-scheme $X$ and an $F$-splitting $\sigma_X$ on $X$, and as morphisms $f \colon (X, \sigma_X) \to (Y, \sigma_Y)$ those $k$-morphisms $f \colon X \to Y$ such that the diagram
\begin{equation}
\label{eq:fsplit-cat}
\begin{tikzcd}[column sep=large]
F_{Y*} f_* \cO_X \arrow[r, equal] & f_* F_{X*} \cO_X \arrow[r, "f_*(\sigma_X)"] & f_* \cO_X \\
F_{Y*} \cO_Y \arrow[u, "F_{Y*}(f^*)"] \arrow[rr, "\sigma_Y"'] & & \cO_Y \arrow[u, "f^*"']
\end{tikzcd}
\end{equation}
commutes.

\begin{prop}[Summary of canonical liftings and descent {\cite{Zda18,AWZ21,AWZ23}}]
\label{prop:awz-toolkit}
Let $k$ be a perfect field of characteristic $p>0$.
\begin{enumerate}[(1)]
\item \emph{(Induced $F$-splitting, \cite[Proposition~2.2(b)]{AWZ23}).} Every Frobenius lifting $(\wt{X}, \wt{F}_X)$ of a smooth $k$-scheme $X$ induces an $F$-splitting $\sigma_{\wt{F}_X} \colon F_{X*}\cO_X \to \cO_X$.
\item \emph{(Zdanowicz's canonical lifting functor, \cite[Theorem~3.6]{Zda18}, \cite[Theorem~2.4]{AWZ23}).} There is a functor $(X, \sigma) \mapsto \wt{X}(\sigma)$ from $\mathbf{FSplit}$ to flat $W_2(k)$-schemes equipped with a functorial identification $\wt{X}(\sigma) \otimes_{W_2(k)} k \simeq X$, where $\cO_{\wt{X}(\sigma)}$ is constructed as the quotient of the length-two Witt sheaf $W_2(\cO_X)$ by the ideal $\{(0, f) : \sigma(f) = 0\}$.
\item \emph{(Uniqueness comparison isomorphism, \cite[Theorem~2.7]{AWZ23}).} For any $k$-scheme $U$, any $F$-splitting $\sigma_U$ on $U$, and any Frobenius lifting $(\wt{U}, \wt{F}_U)$ of $U$, there is a canonical isomorphism $\wt{U}(\sigma_U) \xrightarrow{\sim} \wt{U}$ of $W_2(k)$-liftings of $U$ restricting to $\mathrm{id}_U$ modulo $p$.
\item \emph{(Open-immersion extension with given target lifting; \cite[Theorem~3.3.6(a)(iii)]{AWZ21} and \cite[Theorem~2.10(a.iii)]{AWZ23}).} Let $\iota \colon U \hookrightarrow Y$ be an open immersion of $k$-schemes of finite type such that $U$ satisfies Serre's condition $S_2$ and $\codim_Y(Y \setminus \iota(U)) > 1$ (i.e.\ $\ge 2$). Suppose $(\wt{U}, \wt{F}_U)$ is a Frobenius lifting of $U$, $\wt{Y}$ is a flat $W_2(k)$-lifting of $Y$, and $\iota$ admits a $W_2(k)$-lifting $\wt{\iota} \colon \wt{U} \to \wt{Y}$. Then $F_Y$ lifts to $\wt{Y}$; in particular, $Y$ is $F$-liftable.
\end{enumerate}
\end{prop}

The following proposition is a consequence of the preceding toolkit and Hartogs extension. No codimension assumption is needed on the complement in the source.

\begin{prop}[Asymmetric codimension-$2$ extension]
\label{prop:asym-ext}
Let $k$ be a perfect field of characteristic $p>0$. Let $Y_-$ be a $k$-scheme, let $Y_+$ be a smooth $k$-scheme of finite type, and suppose there exists a scheme $U$ with open immersions $\iota_- \colon U \hookrightarrow Y_-$ and $\iota_+ \colon U \hookrightarrow Y_+$ such that $\codim_{Y_+}(Y_+ \setminus \iota_+(U)) \ge 2$. If $Y_-$ is $F$-liftable, then $Y_+$ is $F$-liftable.
\end{prop}

\begin{proof}
Note first that $U$, being open in $Y_+$, is smooth of finite type over $k$ and hence satisfies Serre's condition $S_2$. Let $(\wt{Y}_-, \wt{F}_{Y_-})$ be a Frobenius lifting of $Y_-$ over $W_2(k)$. Since $\iota_- \colon U \hookrightarrow Y_-$ is an open immersion and $\wt{Y}_-$ has the same underlying topological space as $Y_-$, restricting $(\wt{Y}_-, \wt{F}_{Y_-})$ to $U$ yields a Frobenius lifting $(\wt{U}, \wt{F}_U) \coloneqq (\wt{Y}_-|_U, \wt{F}_{Y_-}|_{\wt{U}})$ of $U$, which by Proposition~\ref{prop:awz-toolkit}(1) induces an $F$-splitting $\sigma_U \coloneqq \sigma_{\wt{F}_U} \colon F_{U*}\cO_U \to \cO_U$ on the smooth $k$-scheme $U$.

Consider now the open immersion $\iota_+ \colon U \hookrightarrow Y_+$. Because $Y_+$ is smooth over the perfect field $k$, $Y_+$ is regular (hence $S_2$) and $F_{Y_+} \colon Y_+ \to Y_+$ is finite and flat, so $F_{Y_+ *}\cO_{Y_+}$ is a finite locally free (in particular, reflexive) $\cO_{Y_+}$-module. Since $\codim_{Y_+}(Y_+ \setminus \iota_+(U)) \ge 2$, algebraic Hartogs extension for reflexive sheaves on regular schemes gives canonical isomorphisms $\alpha \colon \cO_{Y_+} \xrightarrow{\sim} \iota_{+*}\cO_U$ and $\beta \colon F_{Y_+ *}\cO_{Y_+} \xrightarrow{\sim} \iota_{+*}((F_{Y_+ *}\cO_{Y_+})|_U) = \iota_{+*} F_{U*}\cO_U$. Setting $\sigma_+ \coloneqq \alpha^{-1} \circ \iota_{+*}(\sigma_U) \circ \beta \colon F_{Y_+ *}\cO_{Y_+} \to \cO_{Y_+}$, we have $\sigma_+ \circ F_{Y_+}^* = \alpha^{-1} \circ \iota_{+*}(\sigma_U \circ F_U^*) \circ \alpha = \mathrm{id}_{\cO_{Y_+}}$ and $\iota_{+*}(\sigma_U) \circ F_{Y_+ *}(\alpha) = \iota_{+*}(\sigma_U) \circ \beta = \alpha \circ \sigma_+$, so $\sigma_+$ is a global $F$-splitting on $Y_+$ and $\iota_+ \colon (U, \sigma_U) \to (Y_+, \sigma_+)$ is a morphism in $\mathbf{FSplit}$.

Applying Proposition~\ref{prop:awz-toolkit}(2) to $\iota_+$ yields a flat $W_2(k)$-lifting $\wt{Y}_+(\sigma_+)$ of $Y_+$ and a $W_2(k)$-morphism $\wt{\iota}_+^{\,\mathrm{can}} \colon \wt{U}(\sigma_U) \to \wt{Y}_+(\sigma_+)$ lifting $\iota_+$. Composing with the comparison isomorphism $\psi \colon \wt{U} \xrightarrow{\sim} \wt{U}(\sigma_U)$ of Proposition~\ref{prop:awz-toolkit}(3) produces a $W_2(k)$-lifting $\wt{\iota}_+ \coloneqq \wt{\iota}_+^{\,\mathrm{can}} \circ \psi \colon \wt{U} \to \wt{Y}_+(\sigma_+)$ of $\iota_+ \colon U \hookrightarrow Y_+$. Since $U$ is smooth of finite type over $k$ (hence $S_2$) and $\codim_{Y_+}(Y_+ \setminus \iota_+(U)) \ge 2 > 1$, Proposition~\ref{prop:awz-toolkit}(4) shows that $F_{Y_+}$ lifts to $\wt{Y}_+(\sigma_+)$, so $Y_+$ is $F$-liftable.
\end{proof}

\begin{cor}[Small-modification invariance of $F$-liftability]
\label{cor:small-modification}
Let $k$ be a perfect field of characteristic $p>0$, and let $Y_-$ and $Y_+$ be smooth schemes of finite type over $k$ that are isomorphic in codimension $1$; that is, there exist a $k$-scheme $U$ and open immersions $\iota_\pm \colon U \hookrightarrow Y_\pm$ such that $\codim_{Y_-}(Y_- \setminus \iota_-(U)) \ge 2$ and $\codim_{Y_+}(Y_+ \setminus \iota_+(U)) \ge 2$. Then $Y_-$ is $F$-liftable if and only if $Y_+$ is $F$-liftable.
\end{cor}

\begin{proof}
Apply Proposition~\ref{prop:asym-ext} in both directions.
\end{proof}

\begin{rem}
The two open-immersion statements in \cite[Theorem~2.10]{AWZ23} have different hypotheses. Part (b.iii) constructs a target lifting directly when the complement has codimension at least three. In Proposition~\ref{prop:asym-ext}, the extended splitting and the canonical lifting functor first provide a target lifting, so that part (a.iii), which only needs codimension at least two, applies.
\end{rem}

\section{Smooth hypersurfaces in products of projective spaces}
\label{sec:hypersurfaces}

In this section we prove Theorem~\ref{thm:hypersurfaces}, Corollary~\ref{cor:endomorphisms}, and the full classification allowing zero entries in the multidegree (Corollary~\ref{cor:zero-degrees}). Throughout, $k$ denotes an algebraically closed field of arbitrary characteristic $p \ge 0$, and $P = \PP^{m_1} \times \cdots \times \PP^{m_r}$ with $r \ge 1$, $m_i \ge 1$, and $M = \sum_{i=1}^r m_i \ge 4$. Write $\mathrm{pr}_i \colon P \to \PP^{m_i}$ for the $i$-th projection and $\cO_P(a_1,\dots,a_r) \coloneqq \bigotimes_{i=1}^r \mathrm{pr}_i^*\cO_{\PP^{m_i}}(a_i)$, with restriction $\cO_X(a_1,\dots,a_r) \coloneqq \cO_P(a_1,\dots,a_r)|_X$ to a hypersurface $X \subset P$.

We begin with a characteristic-free cohomological obstruction derived from the exterior square of the conormal exact sequence, which eliminates all ambient products with $r \ge 2$ except $\PP^1 \times \PP^m$ ($m \ge 3$).

\begin{lem}[Exterior-square conormal obstruction]
\label{lem:ext-square}
Let $X \subset P = \PP^{m_1} \times \cdots \times \PP^{m_r}$ ($M = \sum_{i=1}^r m_i \ge 4$) be a smooth hypersurface of multidegree $D = (d_1,\dots,d_r) \in \ZZ_{\ge 1}^r$ over $k$ ($\chara k = p \ge 0$). Then $\cO_X(D)$ is ample on $X$ and
\begin{equation}
\label{eq:h1-omega2-lb}
\dim_k H^1\bigl(X, \Omega^2_X \otimes \cO_X(D)\bigr) \;\ge\; \#\{1 \le i \le r : m_i \ge 2\} + \binom{r}{2} - r.
\end{equation}
In particular, if $r \ge 2$ and $X$ satisfies Bott vanishing, then $r = 2$ and $\{m_1, m_2\} = \{1, m\}$ with $m \ge 3$.
\end{lem}

\begin{proof}
Since $d_i \ge 1$ for every $1 \le i \le r$, $\cO_P(D)$ is ample on $P$, and hence $\cO_X(D)$ is ample on $X$. Because $X$ is smooth over $k$, the conormal sequence
\begin{equation}
\label{eq:conormal}
0 \longrightarrow \cO_X(-D) \longrightarrow \Omega^1_P\big|_X \longrightarrow \Omega^1_X \longrightarrow 0
\end{equation}
is an exact sequence of finite locally free $\cO_X$-modules. Denote its first map by $\iota \colon \cO_X(-D) \to \Omega^1_P|_X$. Since $\cO_X(-D)$ has rank $1$, we have $\iota(\ell_1) \wedge \iota(\ell_2) = 0$ in $\Omega^2_P|_X$ over $\ZZ$ (including characteristic $2$, without dividing by $2$), so $\ell \otimes \bar{\omega} \mapsto \iota(\ell) \wedge \omega$ defines a canonical global map $\cO_X(-D) \otimes \Omega^1_X \to \Omega^2_P|_X$. Checking exactness on local splittings of \eqref{eq:conormal} and twisting by $\cO_X(D)$ yields a short exact sequence of locally free sheaves on $X$:
\begin{equation}
\label{eq:ext2-conormal}
0 \longrightarrow \Omega^1_X \longrightarrow \Omega^2_P(D)\big|_X \longrightarrow \Omega^2_X(D) \longrightarrow 0.
\end{equation}

We compute $H^1(X, \Omega^1_X)$ and $H^1(X, \Omega^2_P(D)|_X)$ in arbitrary characteristic $p \ge 0$. First, on any projective space $\PP^m$ ($m \ge 1$) over $k$, the Euler sequence $0 \to \Omega^1_{\PP^m} \to \cO_{\PP^m}(-1)^{\oplus(m+1)} \to \cO_{\PP^m} \to 0$ and the vanishing $H^q(\PP^m, \cO_{\PP^m}(-1)) = 0$ ($\forall q \ge 0$) yield
\begin{equation}
\label{eq:omega1-pm}
H^0(\PP^m, \Omega^1_{\PP^m}) = 0,\qquad \dim_k H^1(\PP^m, \Omega^1_{\PP^m}) = 1,\qquad H^q(\PP^m, \Omega^1_{\PP^m}) = 0 \quad (\forall q \ge 2).
\end{equation}
Moreover, for any integer $d \ge 1$, twisting the Euler sequence on $\PP^m$ by $\cO_{\PP^m}(-d)$ gives $0 \to \Omega^1_{\PP^m}(-d) \to \cO_{\PP^m}(-d-1)^{\oplus(m+1)} \to \cO_{\PP^m}(-d) \to 0$; since $H^q(\PP^m, \cO_{\PP^m}(-c)) = 0$ for all $c \ge 1$ and all $q \neq m$, the long exact sequence forces $H^q(\PP^m, \Omega^1_{\PP^m}(-d)) = 0$ for every $0 \le q < m$. Since all $d_i \ge 1$, the K\"unneth formula on $P = \prod_{i=1}^r \PP^{m_i}$ with $\Omega^1_P = \bigoplus_{i=1}^r \mathrm{pr}_i^*\Omega^1_{\PP^{m_i}}$ implies $H^q(P, \cO_P(-cD)) = 0$ and $H^q(P, \Omega^1_P(-D)) = 0$ for every $c \ge 1$ and $0 \le q \le M - 1$. Because $M \ge 4$, these vanishings hold for $q \in \{1, 2, 3\}$. From the exact sequence $0 \to \cO_P(-2D) \to \cO_P(-D) \to \cO_X(-D) \to 0$ we obtain $H^1(X, \cO_X(-D)) = H^2(X, \cO_X(-D)) = 0$, while $0 \to \Omega^1_P(-D) \to \Omega^1_P \to \Omega^1_P|_X \to 0$ yields $H^1(X, \Omega^1_P|_X) \simeq H^1(P, \Omega^1_P)$. Consequently, \eqref{eq:conormal} and \eqref{eq:omega1-pm} give $\dim_k H^1(X, \Omega^1_X) = \dim_k H^1(P, \Omega^1_P) = r$.

Second, consider the restriction sequence $0 \to \Omega^2_P \to \Omega^2_P(D) \to \Omega^2_P(D)|_X \to 0$ on $P$. Since $P$ is a smooth projective toric variety and $\cO_P(D)$ is ample, Bott vanishing on $P$ (valid in every characteristic $p \ge 0$, e.g.\ by \cite[Theorem~3]{BTLM97}, \cite[Theorem~1.1]{Fuj07}, or directly via K\"unneth and Bott's formula on each factor $\PP^{m_i}$) gives $H^1(P, \Omega^2_P(D)) = H^2(P, \Omega^2_P(D)) = 0$, whence $H^1(X, \Omega^2_P(D)|_X) \simeq H^2(P, \Omega^2_P)$. Decomposing $\Omega^2_P \simeq \bigoplus_{i=1}^r \mathrm{pr}_i^*\Omega^2_{\PP^{m_i}} \oplus \bigoplus_{1 \le i < j \le r} (\mathrm{pr}_i^*\Omega^1_{\PP^{m_i}} \boxtimes \mathrm{pr}_j^*\Omega^1_{\PP^{m_j}})$, we note that $\Omega^2_{\PP^1} = 0$ when $m_i = 1$, while for $m_i \ge 2$ the exterior square of the Euler sequence $0 \to \Omega^2_{\PP^{m_i}} \to \cO_{\PP^{m_i}}(-2)^{\oplus\binom{m_i+1}{2}} \to \Omega^1_{\PP^{m_i}} \to 0$ and $H^1(\PP^{m_i}, \cO(-2)) = H^2(\PP^{m_i}, \cO(-2)) = 0$ (valid for all $m_i \ge 2$) give $H^2(\PP^{m_i}, \Omega^2_{\PP^{m_i}}) \simeq H^1(\PP^{m_i}, \Omega^1_{\PP^{m_i}}) \simeq k$. For each pair $1 \le i < j \le r$, K\"unneth and \eqref{eq:omega1-pm} give $\dim_k H^2(P, \mathrm{pr}_i^*\Omega^1_{\PP^{m_i}} \boxtimes \mathrm{pr}_j^*\Omega^1_{\PP^{m_j}}) = 1$. Thus $\dim_k H^1(X, \Omega^2_P(D)|_X) = \dim_k H^2(P, \Omega^2_P) = \#\{1 \le i \le r : m_i \ge 2\} + \binom{r}{2}$. Combining this with $\dim_k H^1(X, \Omega^1_X) = r$ in the long exact sequence of \eqref{eq:ext2-conormal} proves \eqref{eq:h1-omega2-lb}.

Finally, let $N \coloneqq \#\{i : m_i \ge 2\} + \binom{r}{2} - r = \#\{i : m_i \ge 2\} + \frac{r(r-3)}{2}$:
\begin{itemize}
\item if $r \ge 4$, then $\frac{r(r-3)}{2} \ge 2$, so $N \ge 2 > 0$;
\item if $r = 3$, then $\frac{r(r-3)}{2} = 0$, and since $m_1 + m_2 + m_3 = M \ge 4$, at least one $m_i \ge 2$, so $N \ge 1 > 0$;
\item if $r = 2$ and $m_1, m_2 \ge 2$, then $N = 2 + 1 - 2 = 1 > 0$.
\end{itemize}
Hence $N \le 0$ for $r \ge 2$ occurs solely when $r = 2$ and $\{m_1, m_2\} = \{1, m\}$ with $m = M - 1 \ge 3$.
\end{proof}

Next we analyze the remaining two-factor ambient space $P = \PP^1 \times \PP^m$ ($m \ge 3$).

\begin{lem}[Bidegree analysis on $\PP^1 \times \PP^m$]
\label{lem:p1-pm}
Let $P = \PP^1 \times \PP^m$ with $m \ge 3$, and let $X \subset P$ be a smooth hypersurface of bidegree $(d_1, d_2)$ over $k$ ($\chara k = p \ge 0$) with $d_1 \ge 1$ and $d_2 \ge 2$. Then $X$ fails Bott vanishing; specifically:
\begin{enumerate}[(a)]
\item if $2 \le d_2 \le m$ and $d_1 \ge 1$, then for the ample line bundle $\cA = \cO_X(1, m - d_2 + 1)$,
\[
\dim_k H^1\bigl(X, \Omega^{m-1}_X \otimes \cA\bigr) \;\ge\; d_1\left(2\binom{m + d_2}{d_2} - (m + 1)^2 - 1\right) - 2 \;\ge\; d_1 m - 2 \;\ge\; 1;
\]
\item if $d_2 \ge m + 1$ and $d_1 \ge 2$, then for the ample line bundle $\cA = \cO_X(d_1, d_2 - 1)$,
\[
\dim_k H^{m-1}\bigl(X, \Omega^1_X \otimes \cA\bigr) \;=\; (d_1 - 1)\binom{d_2}{m} \;\ge\; 1;
\]
\item if $d_2 \ge m + 1$ and $d_1 = 1$, write $d_2 = m + s$ with $s \ge 1$; then for the ample line bundle $\cA = \cO_X(1, 1)$,
\[
\dim_k H^1\bigl(X, \Omega^{m-1}_X \otimes \cA\bigr) \;\ge\; 2\binom{2m + 2s}{m} - 3\binom{m + s}{m} - (m + 1)\binom{m + s + 1}{m} \;>\; 0.
\]
\end{enumerate}
\end{lem}

\begin{proof}
Note that $\dim X = m \ge 3$ and $\omega_P \simeq \cO_P(-2, -m-1)$, so adjunction gives $\omega_X \simeq \cO_X(d_1 - 2, d_2 - m - 1)$. Because $\Omega^1_X$ is locally free of rank $m$, the wedge-product pairing $\Omega^1_X \otimes \Omega^{m-1}_X \to \omega_X$ is perfect over any base field, yielding $\Omega^{m-1}_X \simeq T_X \otimes \omega_X \simeq T_X(d_1 - 2, d_2 - m - 1)$. Moreover, dualizing the locally split conormal sequence \eqref{eq:conormal} produces the exact tangent-normal sequence
\begin{equation}
\label{eq:tangent-normal}
0 \longrightarrow T_X \longrightarrow T_P\big|_X \longrightarrow \cO_X(d_1, d_2) \longrightarrow 0,
\end{equation}
where $T_P \simeq (\cO_{\PP^1}(2) \boxtimes \cO_{\PP^m}) \oplus (\cO_{\PP^1} \boxtimes T_{\PP^m})$.

\medskip
\noindent\emph{Case (a): $2 \le d_2 \le m$ and $d_1 \ge 1$.}
Since $m - d_2 + 1 \ge 1$, $\cA = \cO_X(1, m - d_2 + 1)$ is ample and $\Omega^{m-1}_X \otimes \cA \simeq T_X(d_1 - 1, 0)$. Twisting \eqref{eq:tangent-normal} by $\cO_X(d_1 - 1, 0)$ gives
\[
0 \longrightarrow T_X(d_1 - 1, 0) \longrightarrow T_P(d_1 - 1, 0)\big|_X \longrightarrow \cO_X(2d_1 - 1, d_2) \longrightarrow 0.
\]
From $0 \to \cO_P(d_1 - 1, 0) \to \cO_P(2d_1 - 1, d_2) \to \cO_X(2d_1 - 1, d_2) \to 0$ and $H^1(P, \cO_P(d_1 - 1, 0)) = 0$ (as $d_1 - 1 \ge 0$), K\"unneth gives $\dim_k H^0(X, \cO_X(2d_1 - 1, d_2)) = 2 d_1 \binom{m + d_2}{d_2} - d_1$. Next consider $0 \to T_P(-1, -d_2) \to T_P(d_1 - 1, 0) \to T_P(d_1 - 1, 0)|_X \to 0$. Here the kernel $T_P(-1, -d_2) = (\cO_{\PP^1}(1) \boxtimes \cO_{\PP^m}(-d_2)) \oplus (\cO_{\PP^1}(-1) \boxtimes T_{\PP^m}(-d_2))$ has $H^0 = H^1 = 0$: the second summand vanishes in all degrees by $H^\bullet(\PP^1, \cO_{\PP^1}(-1)) = 0$, while the first has $H^0 = H^1 = 0$ because $d_2 \ge 2$ and $m \ge 3$ give $H^0(\PP^m, \cO(-d_2)) = H^1(\PP^m, \cO(-d_2)) = 0$. Meanwhile, $T_P(d_1 - 1, 0) = (\cO_{\PP^1}(d_1 + 1) \boxtimes \cO_{\PP^m}) \oplus (\cO_{\PP^1}(d_1 - 1) \boxtimes T_{\PP^m})$, and the Euler sequence $0 \to \cO_{\PP^m} \to \cO_{\PP^m}(1)^{\oplus(m+1)} \to T_{\PP^m} \to 0$ with $H^1(\PP^m, \cO_{\PP^m}) = 0$ gives $\dim_k H^0(\PP^m, T_{\PP^m}) = (m + 1)^2 - 1$, whence $\dim_k H^0(X, T_P(d_1 - 1, 0)|_X) = (d_1 + 2) + d_1((m + 1)^2 - 1) = d_1(m + 1)^2 + 2$. Since $d_2 \ge 2$ implies $2\binom{m + d_2}{d_2} \ge 2\binom{m + 2}{2} = (m + 2)(m + 1) = (m + 1)^2 + m + 1$, subtracting yields
\[
\dim_k H^1\bigl(X, \Omega^{m-1}_X \otimes \cA\bigr) \;\ge\; d_1\left(2\binom{m + d_2}{d_2} - (m + 1)^2 - 1\right) - 2 \;\ge\; d_1 m - 2 \;\ge\; 1.
\]

\medskip
\noindent\emph{Case (b): $d_2 \ge m + 1$ and $d_1 \ge 2$.}
Here $\cA = \cO_X(d_1, d_2 - 1)$ is ample since $d_1 \ge 2$ and $d_2 - 1 \ge m \ge 3$. Twisting \eqref{eq:conormal} by $\cO_X(d_1, d_2 - 1)$ yields
\[
0 \longrightarrow \cO_X(0, -1) \longrightarrow \Omega^1_P(d_1, d_2 - 1)\big|_X \longrightarrow \Omega^1_X(d_1, d_2 - 1) \longrightarrow 0.
\]
In the restriction sequence $0 \to \Omega^1_P(0, -1) \to \Omega^1_P(d_1, d_2 - 1) \to \Omega^1_P(d_1, d_2 - 1)|_X \to 0$, Bott vanishing on $P$ gives $H^{m-1}(P, \Omega^1_P(d_1, d_2 - 1)) = 0$ and $H^m(P, \Omega^1_P(d_1, d_2 - 1)) = 0$ (as $m - 1 \ge 2 > 0$). Moreover, the kernel $\Omega^1_P(0, -1) = (\Omega^1_{\PP^1} \boxtimes \cO_{\PP^m}(-1)) \oplus (\cO_{\PP^1} \boxtimes \Omega^1_{\PP^m}(-1))$ has vanishing cohomology in \emph{all} degrees: $H^\bullet(\PP^m, \cO_{\PP^m}(-1)) = 0$, and the twisted Euler sequence $0 \to \Omega^1_{\PP^m}(-1) \to \cO_{\PP^m}(-2)^{\oplus(m+1)} \to \cO_{\PP^m}(-1) \to 0$ together with $H^\bullet(\PP^m, \cO_{\PP^m}(-2)) = 0$ (as $m \ge 3$) gives $H^\bullet(\PP^m, \Omega^1_{\PP^m}(-1)) = 0$. Hence both $H^{m-1}(X, \Omega^1_P(d_1, d_2-1)|_X)$ and $H^m(X, \Omega^1_P(d_1, d_2-1)|_X)$ vanish, so the connecting homomorphism gives $H^{m-1}(X, \Omega^1_X(d_1, d_2 - 1)) \xrightarrow{\sim} H^m(X, \cO_X(0, -1))$. From $0 \to \cO_P(-d_1, -d_2 - 1) \to \cO_P(0, -1) \to \cO_X(0, -1) \to 0$ and $H^\bullet(P, \cO_P(0, -1)) = 0$, K\"unneth and Serre duality on $\PP^1$ and $\PP^m$ give $\dim_k H^m(X, \cO_X(0, -1)) = \dim_k H^1(\PP^1, \cO_{\PP^1}(-d_1)) \cdot \dim_k H^m(\PP^m, \cO_{\PP^m}(-d_2 - 1)) = (d_1 - 1)\binom{d_2}{m} \ge 1$.

\medskip
\noindent\emph{Case (c): $d_2 = m + s$ ($s \ge 1$) and $d_1 = 1$.}
Take the ample line bundle $\cA = \cO_X(1, 1)$, so that $\Omega^{m-1}_X \otimes \cA \simeq T_X(0, s)$. Twisting \eqref{eq:tangent-normal} by $\cO_X(0, s)$ gives $0 \to T_X(0, s) \to T_P(0, s)|_X \to \cO_X(1, m + 2s) \to 0$. From $0 \to \cO_P(0, s) \to \cO_P(1, m + 2s) \to \cO_X(1, m + 2s) \to 0$ and $H^1(P, \cO_P(0, s)) = 0$, we obtain $\dim_k H^0(X, \cO_X(1, m + 2s)) = 2\binom{2m + 2s}{m} - \binom{m + s}{m}$. In $0 \to T_P(-1, -m) \to T_P(0, s) \to T_P(0, s)|_X \to 0$, we have $T_P(-1, -m) = (\cO_{\PP^1}(1) \boxtimes \cO_{\PP^m}(-m)) \oplus (\cO_{\PP^1}(-1) \boxtimes T_{\PP^m}(-m))$, whose $H^0$ and $H^1$ both vanish (since $m \ge 3$ implies $H^0(\PP^m, \cO(-m)) = H^1(\PP^m, \cO(-m)) = 0$, while $H^\bullet(\PP^1, \cO(-1)) = 0$). Furthermore, $T_P(0, s) = (\cO_{\PP^1}(2) \boxtimes \cO_{\PP^m}(s)) \oplus (\cO_{\PP^1} \boxtimes T_{\PP^m}(s))$, and the twisted Euler sequence $0 \to \cO_{\PP^m}(s) \to \cO_{\PP^m}(s+1)^{\oplus(m+1)} \to T_{\PP^m}(s) \to 0$ with $H^1(\PP^m, \cO_{\PP^m}(s)) = 0$ yields $\dim_k H^0(X, T_P(0, s)|_X) = \dim_k H^0(P, T_P(0, s)) = 3\binom{m + s}{m} + (m + 1)\binom{m + s + 1}{m} - \binom{m + s}{m}$. Canceling $-\binom{m + s}{m}$ between the two terms gives
\[
\dim_k H^1\bigl(X, \Omega^{m-1}_X(1, 1)\bigr) \;\ge\; \Delta(m, s) \coloneqq 2\binom{2m + 2s}{m} - 3\binom{m + s}{m} - (m + 1)\binom{m + s + 1}{m}.
\]
We verify $\Delta(m, s) > 0$ for all $m \ge 3$ and all $s \ge 1$ by separating $m = 3$ and $m \ge 4$:
\begin{itemize}
\item When $m = 3$, expanding the three binomial coefficients as polynomials in $s$ yields the exact identity
\begin{align*}
\Delta(3, s)
&= 2\binom{2s + 6}{3} - 3\binom{s + 3}{3} - 4\binom{s + 4}{3} \\
&= \frac{2(2s+6)(2s+5)(2s+4) - 3(s+3)(s+2)(s+1) - 4(s+4)(s+3)(s+2)}{6} \\
&= \frac{3s^3 + 22s^2 + 53s + 42}{2} \;>\; 0 \qquad \text{for every } s \ge 1
\end{align*}
(for instance, $\Delta(3, 1) = 60$, $\Delta(3, 2) = 130$, $\Delta(3, 3) = 240$).
\item When $m \ge 4$, note first that $\binom{m+s}{m} < \binom{m+s+1}{m}$, so $3\binom{m+s}{m} + (m+1)\binom{m+s+1}{m} < (m + 4)\binom{m + s + 1}{m}$. Comparing $\binom{2m+2s}{m}$ with $\binom{m+s+1}{m}$ factor by factor, for every $1 \le i \le m$ and $s \ge 1$ we have
\[
2(m + 2s + i) - 3(s + 1 + i) = 2m - i + s - 3 \ge m + s - 3 \ge 4 + 1 - 3 = 2 > 0,
\]
so $\frac{m + 2s + i}{s + 1 + i} > \frac{3}{2}$ for each $1 \le i \le m$, and therefore $\binom{2m + 2s}{m} > \bigl(\frac{3}{2}\bigr)^m \binom{m + s + 1}{m}$. Since $2\bigl(\frac{3}{2}\bigr)^4 = \frac{81}{8} > 8 = 4 + 4$ and $2\bigl(\frac{3}{2}\bigr)^m > m + 4$ for all $m \ge 4$ by induction (as multiplying the left-hand side by $\frac{3}{2}$ increases it by more than $4 > 1$), it follows that $\Delta(m, s) > \bigl(2(3/2)^m - (m + 4)\bigr)\binom{m + s + 1}{m} > 0$ for all $m \ge 4$ and $s \ge 1$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hypersurfaces} and Corollary~\ref{cor:endomorphisms}]
We first check $(4) \Rightarrow (2)$. In case (4a), $X \simeq \PP^{m_1-1}$ is toric. In case (4b), $X \subset \PP^1 \times \PP^m$ ($m \ge 3$) is a smooth hypersurface of bidegree $(d_1, 1)$ ($d_1 \ge 1$), defined by an equation $\sum_{j=0}^m f_j(t_0, t_1)\, y_j = 0$ with $f_0,\dots,f_m \in H^0(\PP^1, \cO_{\PP^1}(d_1))$. These $m+1$ binary forms have no common zero $t \in \PP^1(k)$: otherwise, choosing a local parameter $u$ on $\PP^1$ at $t$ so that $f_j = u g_j$, all partial derivatives of $\sum f_j y_j$ would vanish along the nonempty hyperplane $\{t\} \times \{\sum_{j=0}^m g_j(t) y_j = 0\} \subset X$ (of dimension $\ge m - 1 \ge 2$), contradicting the smoothness of $X$. Hence $(f_0,\dots,f_m)$ defines a surjection $\cO_{\PP^1}^{\oplus(m+1)} \twoheadrightarrow \cO_{\PP^1}(d_1)$ whose kernel $\cK$ is locally free of rank $m$. Setting $\cE \coloneqq \cK^\vee$, dualizing gives $(\cO_{\PP^1}^{\oplus(m+1)})^\vee \twoheadrightarrow \cE$ cutting out $X \simeq \PP_{\PP^1}(\cE) \subset \PP_{\PP^1}\bigl((\cO_{\PP^1}^{\oplus(m+1)})^\vee\bigr) = \PP^1 \times \PP^m$. By Grothendieck's splitting theorem on $\PP^1$, $\cE \simeq \bigoplus_{j=1}^m \cO_{\PP^1}(a_j)$ splits as a direct sum of line bundles, so $X \simeq \PP_{\PP^1}\bigl(\bigoplus_{j=1}^m \cO_{\PP^1}(a_j)\bigr)$ is a smooth projective toric variety.

Next, when $p > 0$, $(2) \Rightarrow (3)$ holds because every toric variety carries its standard toric Frobenius lifting over $W_2(k)$ \cite[Example~3.1.2]{AWZ21}, and $(3) \Rightarrow (1)$ is \cite[Theorem~3]{BTLM97}. When $p = 0$ (and indeed for any $p \ge 0$), $(2) \Rightarrow (1)$ is Bott vanishing for smooth projective toric varieties \cite[Theorem~1.1]{Fuj07}.

Finally, we show $\neg(4) \Rightarrow \neg(1)$. Suppose $X$ does not belong to (4). If $r = 1$, then $P = \PP^M$ with $M \ge 4$ and $d_1 \ge 2$, so $X$ fails Bott vanishing in every characteristic $p \ge 0$ by \cite[Proposition~3.2]{KT25}. If $r \ge 2$ and $P$ is not of the form $\PP^1 \times \PP^m$ or $\PP^m \times \PP^1$ ($m \ge 3$), then $X$ fails Bott vanishing by Lemma~\ref{lem:ext-square}. Lastly, if $P = \PP^1 \times \PP^m$ ($m \ge 3$) up to swapping factors, then $\neg(4)$ means $d_1 \ge 1$ and $d_2 \ge 2$, so $X$ fails Bott vanishing by Lemma~\ref{lem:p1-pm}. This completes the proof of Theorem~\ref{thm:hypersurfaces}. Corollary~\ref{cor:endomorphisms} now follows immediately from \cite[Theorem~C]{KT25}, which asserts that any normal projective variety admitting an int-amplified endomorphism of degree invertible in $k$ satisfies Bott vanishing.
\end{proof}

For completeness, we record what happens in positive characteristic when some entries of the multidegree are allowed to vanish.

\begin{cor}[$F$-liftability with zero multidegree entries]
\label{cor:zero-degrees}
Let $k$ be an algebraically closed field of characteristic $p>0$, and let $X \subset \PP^{m_1} \times \cdots \times \PP^{m_r}$ ($\dim X \ge 3$) be a smooth connected hypersurface of nonzero multidegree $(d_1,\dots,d_r) \in \ZZ_{\ge 0}^r \setminus \{0\}$. Reordering the factors so that $d_1,\dots,d_{r_0} \ge 1$ and $d_{r_0+1} = \cdots = d_r = 0$ ($1 \le r_0 \le r$), we have $X \simeq X_0 \times \prod_{j=r_0+1}^r \PP^{m_j}$, where $X_0 \subset P_0 \coloneqq \prod_{i=1}^{r_0} \PP^{m_i}$ is a smooth connected hypersurface of strictly positive multidegree $D_0 = (d_1,\dots,d_{r_0}) \in \ZZ_{\ge 1}^{r_0}$. Then $X$ is globally $F$-liftable if and only if $X_0$ is globally $F$-liftable, which holds in precisely the following cases:
\begin{enumerate}[(1)]
\item $\dim X_0 = 0$: $(P_0; D_0) = (\PP^1; 1)$, so $X_0$ is a point and $X \simeq \prod_{j=2}^r \PP^{m_j}$ is toric;
\item $\dim X_0 = 1$: either $(P_0; D_0) \in \{(\PP^2; 1), (\PP^2; 2), (\PP^1 \times \PP^1; (d_1, 1)), (\PP^1 \times \PP^1; (1, d_2))\}$ ($X_0 \simeq \PP^1$, $X$ toric), or $(P_0; D_0) \in \{(\PP^2; 3), (\PP^1 \times \PP^1; (2, 2))\}$ with $X_0 = E$ an \emph{ordinary} elliptic curve (in which case $X \simeq E \times \prod_{j>r_0} \PP^{m_j}$ is a non-toric trivial toric fibration over an ordinary abelian variety, conforming to \cite[Conjecture~1]{AWZ21});
\item $\dim X_0 = 2$: $(P_0; D_0)$ is one of $(\PP^3; 1)$, $(\PP^3; 2)$, $(\PP^1 \times \PP^2; (d_1, 1))$ (or $(1, d_2)$ on $\PP^2 \times \PP^1$), or $((\PP^1)^3; (1, 1, 1))$ (in all of which $X_0$ is a toric surface---$\PP^2$, $\PP^1 \times \PP^1$, a Hirzebruch surface, or $\mathrm{dP}_6$---and $X$ is toric);
\item $\dim X_0 \ge 3$: $(P_0; D_0)$ belongs to the toric list of Theorem~\ref{thm:hypersurfaces}(4).
\end{enumerate}
\end{cor}

\begin{proof}
By \cite[Corollary~2.11]{AWZ23} (= \cite[Corollary~3.3.8]{AWZ21}), $X \simeq X_0 \times \prod_{j>r_0} \PP^{m_j}$ is $F$-liftable if and only if $X_0$ is $F$-liftable. Case (4) is Theorem~\ref{thm:hypersurfaces}; case (1) is immediate because a connected smooth divisor of degree $d_1 \ge 1$ in $\PP^1$ has $d_1 = 1$; and case (2) follows from the fact that a smooth projective curve $X_0$ is $F$-liftable if and only if $g(X_0) = 0$ or $X_0$ is an ordinary elliptic curve \cite[Example~3.1.3 and Proposition~3.2.1(c)]{AWZ21}.

In case (3), $\dim P_0 = 3$ and $D_0 \in \ZZ_{\ge 1}^{r_0}$, so $\cO_{P_0}(D_0)$ is ample; by K\"unneth $H^1(P_0, \cO_{P_0}) = 0$ and $H^2(P_0, \cO_{P_0}(-D_0)) = 0$, whence $H^1(X_0, \cO_{X_0}) = 0$. In the surface classification \cite[Theorem~6.9]{AWZ23}, types (i)--(iii) (ordinary abelian, hyperelliptic, and ruled surfaces over an ordinary elliptic curve) either have $\dim \Alb(X_0) \ge 1$ (ordinary abelian and elliptic ruled surfaces) or are nontrivial finite \'etale quotients of products of ordinary elliptic curves (hyperelliptic surfaces, ruled out by the Lefschetz hyperplane theorem $\pi_1^{\text{\'et}}(X_0) \simeq \pi_1^{\text{\'et}}(P_0) = \{1\}$ \cite[Exp.~XII, Corollaire~3.5]{SGA2}). Thus $X_0$ is $F$-liftable if and only if $X_0$ is a toric surface.
\begin{itemize}
\item For $P_0 = \PP^3$, $d_1 \in \{1,2\}$ gives $\PP^2$ and $\PP^1 \times \PP^1$ (toric); $d_1 = 3$ gives a smooth cubic surface (non-toric, as $(-K_{X_0})^2 = 3$ whereas the five smooth toric del Pezzo surfaces have $(-K)^2 \ge 6$); and $d_1 \ge 4$ gives $\kappa(X_0) \ge 0$, which cannot be toric.
\item For $P_0 = \PP^1 \times \PP^2$, $d_2 = 1$ gives a Hirzebruch surface $\PP_{\PP^1}(\cE)$ (toric). For $d_1 \ge 2$ and $d_2 \ge 2$, the proof of Lemma~\ref{lem:p1-pm}(b) applies verbatim at $m = 2$ (as $H^\bullet(\PP^2, \cO(-1)) = H^\bullet(\PP^2, \cO(-2)) = 0$), giving $\dim_k H^1(X_0, \Omega^1_{X_0}(d_1, d_2 - 1)) = (d_1 - 1)\binom{d_2}{2} \ge 1$, so $X_0$ fails Bott vanishing and is not toric. Likewise, for $d_1 = 1$ and $d_2 = 2 + s$ ($s \ge 1$), the proof of Lemma~\ref{lem:p1-pm}(c) applies verbatim at $m = 2$, giving $\dim_k H^1(X_0, \Omega^1_{X_0}(1, 1)) \ge 2\binom{2s+4}{2} - 3\binom{s+2}{2} - 3\binom{s+3}{2} = s^2 + 2s \ge 3 > 0$. Finally, $(d_1, d_2) = (1, 2)$ gives the quintic del Pezzo surface $X_0 \simeq \mathrm{dP}_5 \simeq \Bl_4(\PP^2)$ ($K_{X_0}^2 = 5 < 6$, non-toric, hence non-$F$-liftable---even though $\mathrm{dP}_5 \times \prod_{j>2} \PP^{m_j}$ satisfies Bott vanishing by \cite[Theorem~2.1]{Tot20}).
\item For $P_0 = (\PP^1)^3$ with $1 \le d_1 \le d_2 \le d_3$: $(1, 1, 1)$ gives a smooth del Pezzo surface of degree $(-K_{X_0})^2 = 6$, which is toric. If $d_3 \ge 2$ and $d_1 \ge 2$, twisting the conormal sequence by the ample bundle $\cO_{X_0}(d_1, d_2, d_3 - 1)$ as in Lemma~\ref{lem:p1-pm}(b) yields $\dim_k H^1(X_0, \Omega^1_{X_0}(d_1, d_2, d_3 - 1)) = \dim_k H^2(X_0, \cO_{X_0}(0, 0, -1)) = (d_1 - 1)(d_2 - 1) d_3 \ge 2$. Lastly, if $d_1 = 1$ and $d_3 \ge 2$, write the defining equation as $x_0^{(1)} h_0 + x_1^{(1)} h_1 = 0$, where $h_0, h_1$ have bidegree $(d_2, d_3)$ on $\PP^1 \times \PP^1$. Smoothness of $X_0$ forces $Z' = \{h_0 = h_1 = 0\} \subset \PP^1 \times \PP^1$ to be a smooth $0$-dimensional subscheme consisting of $2 d_2 d_3 \ge 4$ distinct points, with $\mathrm{pr}_{23} \colon X_0 \xrightarrow{\sim} \Bl_{Z'}(\PP^1 \times \PP^1)$. If $X_0$ were $F$-liftable, descending its Frobenius lifting to $\PP^1 \times \PP^1$ via \cite[Theorem~2.10(b.ii)]{AWZ23} and applying \cite[Lemmas~6.1 and~6.3]{AWZ23} would force $Z' \subseteq \Sing(D_{\wt{F}_0})$, where $\Sing(D_{\wt{F}_0}) \subset \PP^1 \times \PP^1$ has size at most $4$ and is contained in a $2 \times 2$ product grid $\{a_1, a_2\} \times \{b_1, b_2\}$. This rules out $2 d_2 d_3 \ge 6$ immediately; and when $(d_1, d_2, d_3) = (1, 1, 2)$ ($|Z'| = 4$), changing coordinates so $\{a_1, a_2\} = \{[1:0], [0:1]\}$ and $\{b_1, b_2\} = \{[1:0], [0:1]\}$ forces every $(1, 2)$-form vanishing on $Z'$ to be a multiple of $(c_0 y_0 + c_1 y_1) z_0 z_1$, contradicting $\dim Z' = 0$. \qedhere
\end{itemize}
\end{proof}

\section{Configuration quotients and images of toric varieties}
\label{sec:git}

We now prove Theorem~\ref{thm:quotients} and Corollary~\ref{cor:toric-images}. We give integral charts for the quotient geometry used in the proof, building on \cite{Tor25,Ric26}. The construction also treats characteristic two.

\subsection{Integral models and toric chambers over \texorpdfstring{$\Spec \ZZ$}{Spec Z}}
\label{subsec:specZ-git}

Let $n \ge 4$ and set $X_{\ZZ} \coloneqq (\PP^1_{\ZZ})^n$, with homogeneous coordinates $p_r = [x_r : y_r]$ on the $r$-th factor ($1 \le r \le n$) and Pl\"ucker minors $p_{r, s} \coloneqq x_r y_s - y_r x_s$ ($1 \le r, s \le n$).
Let $\vec{d} = (d_1,\dots,d_n) \in \ZZ_{\ge 1}^n$ satisfy $d_1 \ge d_2 \ge \cdots \ge d_n \ge 1$, $D \coloneqq \sum_{i=1}^n d_i$ even, $d_1 < D/2$, and the no-wall condition \eqref{eq:no-sss}. Consider the diagonal action of $\GL_{2,\ZZ}$ on $X_{\ZZ}$ (via $[x_r : y_r] \mapsto [a x_r + b y_r : c x_r + d y_r]$), which factors through $\PGL_{2,\ZZ} = \GL_{2,\ZZ}/\GG_{m,\ZZ}$. On the ample line bundle $\cO_{X_{\ZZ}}(d_1,\dots,d_n)$, twisting the tautological $\GL_{2,\ZZ}$-linearization by the character $\det^{-D/2} \colon \GL_{2,\ZZ} \to \GG_{m,\ZZ}$ (well-defined because $D$ is even) makes the central subgroup $\GG_{m,\ZZ} \subset \GL_{2,\ZZ}$ act trivially ($\lambda^D \cdot (\lambda^2)^{-D/2} = 1$ as group schemes over $\Spec \ZZ$), and therefore defines a canonical $\PGL_{2,\ZZ}$-linearized ample line bundle $\cL_{\ZZ}$ on $X_{\ZZ}$ over $\Spec \ZZ$.

\begin{prop}[Smooth $\Spec \ZZ$-models and toric slice criterion]
\label{prop:git-specZ}
Let $n \ge 4$ and let $\vec{d} = (d_1,\dots,d_n)$ satisfy $d_1 \ge \cdots \ge d_n \ge 1$, $D = \sum_{i=1}^n d_i$ even, $d_1 < D/2$, and condition \eqref{eq:no-sss}.
\begin{enumerate}[(1)]
\item Over every geometric point $\Spec k \to \Spec \ZZ$ ($\chara k = p \ge 0$), the Hilbert--Mumford semistable and stable loci of $\cL_k$ coincide and are given by
\begin{equation}
\label{eq:stable-locus}
X_k^{ss}(\cL_k) = X_k^s(\cL_k) = \Bigl\{(p_1,\dots,p_n) \in (\PP^1_k)^n : \sum_{i \,:\, p_i = q} d_i < \frac{D}{2} \;\; \forall\, q \in \PP^1(k)\Bigr\}.
\end{equation}
The open subscheme $X_{\ZZ}^s(\cL_{\ZZ}) \subset X_{\ZZ}$ is a Zariski-locally trivial principal $\PGL_{2,\ZZ}$-bundle over a smooth projective $\ZZ$-scheme $Y_{\cL,\ZZ}$ of relative dimension $n - 3$, and for every field $k$ the natural base-change map induces an isomorphism $Y_{\cL,\ZZ} \times_{\Spec \ZZ} \Spec k \xrightarrow{\sim} Y_{\cL,k} = (\PP^1_k)^n \git_{\cL_k} \PGL_{2,k}$.
\item If $d_1 + d_2 > D/2$, then $Y_{\cL,\ZZ}$ is a smooth projective split toric scheme over $\Spec \ZZ$; in particular, $Y_{\cL,k}$ is a smooth projective toric variety over every algebraically closed field $k$ of characteristic $p \ge 0$.
\end{enumerate}
\end{prop}

\begin{proof}
(1) Over any algebraically closed field $k$, the Hilbert--Mumford numerical criterion for $n$ weighted points on $\PP^1_k$ \cite[Chapter~2 and Proposition~4.1]{MFK94} characterizes semistability (resp.\ stability) by $\sum_{p_i = q} d_i \le D/2$ (resp.\ $< D/2$) for all $q \in \PP^1(k)$; condition \eqref{eq:no-sss} makes the two identical, establishing \eqref{eq:stable-locus}. Notice that $X_k^s(\cL_k)$ is always nonempty (since $k$ is infinite and $d_1 < D/2$, any $n$-tuple of pairwise distinct points is stable), and every stable tuple $(p_1,\dots,p_n) \in X_k^s(\cL_k)$ takes at least three distinct values in $\PP^1(k)$: if $\{p_1,\dots,p_n\} \subseteq \{q_1, q_2\}$, then $\sum_{p_i = q_1} d_i + \sum_{p_i = q_2} d_i = D$ would force one of the two sums to be at least $D/2$.

Consequently, the open subscheme $X_{\ZZ}^s(\cL_{\ZZ}) \subset X_{\ZZ}$ (the complement of the flat closed diagonal strata $\Delta_{I,\ZZ} = \{p_i = p_j\ (\forall i,j \in I)\}$ with $\sum_{i \in I} d_i > D/2$) is covered over $\Spec \ZZ$ by the $\binom{n}{3}$ $\PGL_{2,\ZZ}$-invariant open subschemes
\[
W_{a, b, c} \;\coloneqq\; \bigl\{(p_1,\dots,p_n) \in X_{\ZZ}^s(\cL_{\ZZ}) : p_{a,b}\, p_{b,c}\, p_{a,c} \neq 0\bigr\} \qquad (1 \le a < b < c \le n).
\]
On $W_{a,b,c}$, for any $\ZZ$-scheme $T$ and $T$-point $(p_1,\dots,p_n) \in W_{a,b,c}(T)$ with local homogeneous coordinates $p_r = [x_r : y_r]$, consider the $2 \times 2$ matrix
\[
M(p_a, p_b, p_c) \;\coloneqq\;
\begin{pmatrix}
p_{c, b}\, y_a & -p_{c, b}\, x_a \\[3pt]
p_{c, a}\, y_b & -p_{c, a}\, x_b
\end{pmatrix}.
\]
Its determinant is $p_{c,b}\, p_{c,a}\, p_{a,b} \in \cO_T^\times$, and scaling $(x_a,y_a), (x_b,y_b), (x_c,y_c)$ by units $\lambda_a, \lambda_b, \lambda_c$ multiplies $M(p_a,p_b,p_c)$ by the single scalar $\lambda_a \lambda_b \lambda_c$, so its class $[M(p_a,p_b,p_c)] \in \PGL_2(T)$ is globally well-defined on $W_{a,b,c}$ over $\Spec \ZZ$. Direct multiplication gives
\[
\begin{aligned}
[M(p_a,p_b,p_c)]\cdot p_a&=[0:1]=0,\\
[M(p_a,p_b,p_c)]\cdot p_b&=[1:0]=\infty,\\
[M(p_a,p_b,p_c)]\cdot p_c&=[1:1]=1.
\end{aligned}
\]
Setting $Z_{a,b,c} \coloneqq W_{a,b,c} \cap \{p_a = 0,\ p_b = \infty,\ p_c = 1\}$ (an open subscheme of $(\PP^1_{\ZZ})^{n-3}$, hence smooth of relative dimension $n-3$ over $\Spec \ZZ$), the action map
\begin{equation}
\label{eq:pgl2-triv}
\PGL_{2,\ZZ} \times_{\Spec \ZZ} Z_{a,b,c} \;\xrightarrow{\;\sim\;}\; W_{a,b,c}
\end{equation}
is an isomorphism of $\ZZ$-schemes with inverse $p \mapsto \bigl([M(p_a,p_b,p_c)]^{-1},\ [M(p_a,p_b,p_c)] \cdot p\bigr)$. Thus $\PGL_{2,\ZZ}$ acts freely on $X_{\ZZ}^s(\cL_{\ZZ})$ in the Zariski topology, and gluing the charts $Z_{a,b,c}$ produces a smooth separated $\ZZ$-scheme $Y_{\cL,\ZZ} = X_{\ZZ}^s(\cL_{\ZZ})/\PGL_{2,\ZZ}$ of relative dimension $n-3$ whose formation commutes with arbitrary base change $S \to \Spec \ZZ$ (since Zariski-locally trivial principal bundle quotients commute with all base changes). To check projectivity, set
\[
R_{\ZZ}=\bigoplus_{m\ge0}
H^0(X_{\ZZ},\cL_{\ZZ}^{\otimes m})^{\PGL_{2,\ZZ}},
\qquad
R_k=\bigoplus_{m\ge0}
H^0(X_k,\cL_k^{\otimes m})^{\PGL_{2,k}}.
\]
By Seshadri's geometric reductivity theorem \cite[Theorem~2]{Ses77} (see also \cite[Appendix to Chapter~1, Theorem~G.2]{MFK94}), the schemes $\Proj R_{\ZZ}$ and $\Proj R_k$ are projective and are geometric quotients of the corresponding semistable loci. These loci are stable. Uniqueness of categorical quotients identifies $Y_{\cL,\ZZ}$ with $\Proj R_{\ZZ}$ and identifies its fiber over $k$ with $\Proj R_k$.

(2) Assume now that $d_1 + d_2 > D/2$. Then every point $(p_1,\dots,p_n) \in X_{\ZZ}^s(\cL_{\ZZ})$ satisfies $p_{1,2} \neq 0$ (as $p_1 = p_2$ would yield weight at least $d_1 + d_2 > D/2$), so $X_{\ZZ}^s(\cL_{\ZZ})$ is covered by the $n-2$ open charts $W_{1, 2, c}$ ($3 \le c \le n$). Let $V_{\ZZ} \coloneqq \{0\} \times \{\infty\} \times (\PP^1_{\ZZ})^{n-2} \subset X_{\ZZ}$ and $U'_{\ZZ} \coloneqq V_{\ZZ} \cap X_{\ZZ}^s(\cL_{\ZZ}) \subset (\PP^1_{\ZZ})^{n-2}$, and note that $\Stab_{\PGL_{2,\ZZ}}(0, \infty)$ is the split $1$-dimensional torus $H_{\ZZ} \simeq \GG_{m,\ZZ}$ acting via $t \cdot [x : y] = [t x : y]$. On each chart $W_{1,2,c}$, we have $U'_{\ZZ} \cap W_{1,2,c} \simeq H_{\ZZ} \times_{\Spec \ZZ} Z_{1,2,c}$, so \eqref{eq:pgl2-triv} induces a global $\PGL_{2,\ZZ}$-equivariant isomorphism $\PGL_{2,\ZZ} \times^{H_{\ZZ}} U'_{\ZZ} \xrightarrow{\sim} X_{\ZZ}^s(\cL_{\ZZ})$ and hence an isomorphism $U'_{\ZZ} / H_{\ZZ} \xrightarrow{\sim} X_{\ZZ}^s(\cL_{\ZZ}) / \PGL_{2,\ZZ} = Y_{\cL,\ZZ}$.
We claim that $U'_{\ZZ} \subseteq (\PP^1_{\ZZ})^{n-2}$ is stable under the componentwise action of the full $(n-2)$-torus $T_{\ZZ} \coloneqq (\GG_{m,\ZZ})^{n-2}$ given by $(t_3,\dots,t_n) \cdot ([x_3:y_3],\dots,[x_n:y_n]) = ([t_3 x_3 : y_3],\dots,[t_n x_n : y_n])$. It suffices to check this on geometric fibers $\Spec k$: suppose $(0, \infty, p_3, \dots, p_n) \notin X_k^s(\cL_k)$, so there exists $q \in \PP^1(k)$ whose total weight exceeds $D/2$. If $q \notin \{0, \infty\}$, then $p_1 = 0 \neq q$ and $p_2 = \infty \neq q$, so the set $J = \{i : p_i = q\}$ would be contained in $\{3,\dots,n\}$; however, $d_1 + d_2 > D/2$ implies
\[
\sum_{i \in J} d_i \;\le\; \sum_{i=3}^n d_i \;=\; D - (d_1 + d_2) \;<\; \frac{D}{2},
\]
a contradiction. Thus $q \in \{0, \infty\}$, which means that $(p_3,\dots,p_n) \in U'_k$ if and only if
\[
d_1 + \sum_{\substack{3 \le i \le n \\ p_i = 0}} d_i < \frac{D}{2}
\qquad\text{and}\qquad
d_2 + \sum_{\substack{3 \le i \le n \\ p_i = \infty}} d_i < \frac{D}{2}.
\]
Since $0$ and $\infty$ are fixed by $\GG_m$ on each factor $\PP^1$, this condition is preserved by $T_{\ZZ}$, and $U'_{\ZZ}$ contains the open torus $(\GG_{m,\ZZ})^{n-2} = (\PP^1_{\ZZ} \setminus \{0,\infty\})^{n-2}$ (as $d_2 \le d_1 < D/2$). Finally, $H_{\ZZ}$ equals the diagonal subtorus $\Delta(\GG_{m,\ZZ}) \subset T_{\ZZ}$, so the quotient split torus $\overline{T}_{\ZZ} \coloneqq T_{\ZZ}/\Delta(\GG_{m,\ZZ}) \simeq (\GG_{m,\ZZ})^{n-3}$ acts on $Y_{\cL,\ZZ} \simeq U'_{\ZZ}/\Delta(\GG_{m,\ZZ})$ with dense open orbit $\overline{T}_{\ZZ}$. Hence $Y_{\cL,\ZZ}$ is a smooth projective split toric scheme over $\Spec \ZZ$.
\end{proof}

\subsection{Explicit Pl\"ucker blow-up reduction for non-toric chambers}
\label{subsec:plucker}

Suppose now that $d_1 + d_2 < D/2$; this forces $n \ge 5$ (if $n = 4$, then $D \le 2(d_1 + d_2)$ and \eqref{eq:no-sss} force $d_1 + d_2 > D/2$). For every $n \ge 5$, consider the distinguished polarization weight vector $\vec{b}_n \coloneqq (4n - 14, 4, 4, \dots, 4) \in \ZZ_{\ge 1}^n$. Its total weight is $B = (4n - 14) + 4(n - 1) = 8n - 18$ (even), and $B/2 = 4n - 9$ is odd whereas every entry of $\vec{b}_n$ is even, so $\vec{b}_n$ satisfies \eqref{eq:no-sss} with $b_1 = 4n - 14 < 4n - 9$ and $b_1 + b_2 = 4n - 10 < 4n - 9$. As discussed in \S\ref{sec:intro}, the birational equivalence of all chambers with $d_1 + d_2 < D/2$ and the identification $Y_{\vec{b}_n} \simeq \Bl_{n-1}(\PP^{n-3})$ go back to classical VGIT and weighted pointed curve moduli \cite{Kap93a,Kap93b,Tha96,DH98,Has03,CT20a,CT20b,Ric26}; the next lemma verifies both properties scheme-theoretically over $\Spec \ZZ$ (and in all characteristics $p \ge 2$).

\begin{lem}[Codimension-$2$ comparison and Pl\"ucker blow-up isomorphism over $\Spec \ZZ$]
\label{lem:plucker-blowup}
Let $n \ge 5$.
\begin{enumerate}[(1)]
\item Over any algebraically closed field $k$ of characteristic $p \ge 0$, if $\cL = \cO_{(\PP^1_k)^n}(d_1,\dots,d_n)$ satisfies $d_1 \ge \cdots \ge d_n \ge 1$, $D$ even, \eqref{eq:no-sss}, and $d_1 + d_2 < D/2$, then $Y_{\cL,k}$ and $Y_{\vec{b}_n,k}$ are isomorphic in codimension $1$ via the nonempty open subscheme $U_{\mathrm{com}} \coloneqq (X_k^s(\cL_k) \cap X_k^s(\vec{b}_n)) / \PGL_{2,k}$.
\item Over $\Spec \ZZ$, let $Q_2 = [1:0:\cdots:0],\dots,Q_{n-1} = [0:\cdots:0:1]$ and $Q_n = [1:1:\cdots:1]$ in $\PP^{n-3}(\ZZ)$ (homogeneous coordinates $[Y_2 : \cdots : Y_{n-1}]$) be the $n - 1 = (n - 3) + 2$ standard points in general linear position. Then the $n - 2$ $\PGL_{2,\ZZ}$-invariant Pl\"ucker sections of multidegree $(n - 3, 1, \dots, 1)$,
\begin{equation}
\label{eq:plucker-sections}
S_j \;\coloneqq\; p_{j, n} \prod_{i \in \{2,\dots,n-1\} \setminus \{j\}} p_{1, i} \qquad (2 \le j \le n - 1),
\end{equation}
are basepoint-free on $X_{\ZZ}^s(\vec{b}_n)$ and induce an isomorphism $\bar{\pi} \colon Y_{\vec{b}_n,\ZZ} \xrightarrow{\sim} \Bl_{\{Q_2,\dots,Q_n\}}(\PP^{n-3}_{\ZZ})$.
\end{enumerate}
\end{lem}

\begin{proof}
(1) Because $d_1 \ge \cdots \ge d_n$ and $d_1 + d_2 < D/2$, every $2$-element subset of $\{1,\dots,n\}$ has weight sum at most $d_1 + d_2 < D/2$, so every unstable subset $I \subseteq \{1,\dots,n\}$ with $\sum_{i \in I} d_i > D/2$ satisfies $|I| \ge 3$. Since the diagonal stratum $\Delta_I = \{p_i = p_j\ (\forall i,j \in I)\} \subset (\PP^1_k)^n$ has codimension $|I| - 1 \ge 2$, we obtain $\codim_{(\PP^1_k)^n} X_k^{us}(\cL_k) \ge 2$. In particular, for $\vec{b}_n$, a subset $I$ satisfies $\sum_{i \in I} b_i > 4n - 9$ if and only if either $1 \in I$ and $|I| \ge 3$ (since $(4n-14) + 4(|I|-1) > 4n - 9 \Leftrightarrow |I| \ge 3$), or $1 \notin I$ and $|I| \ge n - 2 \ge 3$ (since $4|I| > 4n - 9 \Leftrightarrow |I| \ge n - 2$). Thus
\begin{equation}
\label{eq:bn-stability}
(p_1,\dots,p_n) \in X_k^s(\vec{b}_n) \;\Longleftrightarrow\;
\begin{cases}
\text{(i) } p_1 = p_i \text{ for at most one } i \in \{2,\dots,n\},\text{ and}\\
\text{(ii) at most } n - 3 \text{ among } p_2,\dots,p_n \text{ coincide in } \PP^1(k),
\end{cases}
\end{equation}
and $\codim_{(\PP^1_k)^n} X_k^{us}(\vec{b}_n) = 2$. Because $k$ is infinite, $X_k^s(\cL_k) \cap X_k^s(\vec{b}_n)$ contains all $n$-tuples of pairwise distinct points and is therefore nonempty. Since $X_k^s(\cL_k) \to Y_{\cL,k}$ and $X_k^s(\vec{b}_n) \to Y_{\vec{b}_n,k}$ are principal $\PGL_{2,k}$-bundles (smooth of constant relative dimension $3$), we have
\[
\codim_{Y_{\cL,k}}(Y_{\cL,k} \setminus U_{\mathrm{com}}) = \codim_{X_k^s(\cL_k)}\bigl(X_k^s(\cL_k) \cap X_k^{us}(\vec{b}_n)\bigr) \ge 2,
\]
and symmetrically $\codim_{Y_{\vec{b}_n,k}}(Y_{\vec{b}_n,k} \setminus U_{\mathrm{com}}) \ge 2$.

(2) Each $S_j$ in \eqref{eq:plucker-sections} is homogeneous of degree $n - 3$ in $p_1$ and degree $1$ in $p_2,\dots,p_n$, and transforms under $\GL_{2,\ZZ}$ by $\det^{n-2}$, so $(S_2,\dots,S_{n-1})$ are $\PGL_{2,\ZZ}$-invariant global sections of $\cO_{X_{\ZZ}}(n-3,1,\dots,1) \otimes \det^{-(n-2)}$. To check basepoint-freeness on $X_{\ZZ}^s(\vec{b}_n)$, let $(p_1,\dots,p_n) \in X_k^s(\vec{b}_n)$ over any geometric fiber $\Spec k$ and suppose $S_2 = \cdots = S_{n-1} = 0$:
\begin{itemize}
\item if $p_1 \neq p_i$ for all $2 \le i \le n - 1$, then $p_{1,i} \neq 0$ for all $2 \le i \le n - 1$, so $S_j = 0$ forces $p_{j,n} = 0$ for all $2 \le j \le n - 1$, i.e.\ $p_2 = p_3 = \cdots = p_n$, violating \eqref{eq:bn-stability}(ii);
\item if $p_1 = p_{j_0}$ for some $j_0 \in \{2,\dots,n-1\}$, then by \eqref{eq:bn-stability}(i) $p_1 \neq p_i$ for all $i \in \{2,\dots,n\} \setminus \{j_0\}$ (in particular $p_{j_0} = p_1 \neq p_n$, so $p_{j_0,n} \neq 0$ and $p_{1,i} \neq 0$ for all $i \in \{2,\dots,n-1\} \setminus \{j_0\}$), whence $S_{j_0} \neq 0$, a contradiction.
\end{itemize}
Thus $(S_2 : \cdots : S_{n-1})$ defines a projective $\ZZ$-morphism $\pi \colon Y_{\vec{b}_n,\ZZ} \to \PP^{n-3}_{\ZZ}$.

On $X_{\ZZ}^s(\vec{b}_n)$, the $n - 1$ smooth divisors $\wt{E}_r \coloneqq \{p_{1,r} = 0\} \cap X_{\ZZ}^s(\vec{b}_n)$ ($2 \le r \le n$) are pairwise disjoint by \eqref{eq:bn-stability}(i), descending to pairwise disjoint smooth divisors $E_2,\dots,E_n \subset Y_{\vec{b}_n,\ZZ}$. Let us inspect $\pi$ on an open cover of $Y_{\vec{b}_n,\ZZ}$:
\begin{enumerate}[(a)]
\item \emph{Away from $\bigcup_{r=2}^n E_r$:} On $\{p_{1,r} \neq 0\ (\forall 2 \le r \le n)\}/\PGL_{2,\ZZ}$, normalizing $p_1 = [1:0] = \infty$ writes $p_r = [z_r : 1]$ ($2 \le r \le n$) modulo the affine group $\mathrm{Aff}_{1,\ZZ} = \{z \mapsto a z + b\}$. Setting $w_j \coloneqq z_j - z_n$ ($2 \le j \le n - 1$) quotients out translations $\GG_{a,\ZZ}$, and scaling by $\GG_{m,\ZZ}$ identifies the locus satisfying \eqref{eq:bn-stability}(ii) with $[w_2 : \cdots : w_{n-1}] \in \PP^{n-3}_{\ZZ} \setminus \{Q_2,\dots,Q_n\}$ (indeed, $n - 2$ of $z_2,\dots,z_n$ coincide if and only if either $n - 3$ of $w_2,\dots,w_{n-1}$ vanish, giving $Q_2,\dots,Q_{n-1}$, or $w_2 = \cdots = w_{n-1} \neq 0$, giving $Q_n$). In this gauge $p_{1,i} = 1$ and $p_{j,n} = w_j$, so $S_j = w_j$, showing that $\pi$ restricts to an isomorphism
\[
Y_{\vec{b}_n,\ZZ} \setminus \bigcup_{r=2}^n E_r \;\xrightarrow{\;\sim\;}\; \PP^{n-3}_{\ZZ} \setminus \{Q_2,\dots,Q_n\}.
\]
\item \emph{Neighborhoods of $E_r$ ($2 \le r \le n - 1$):} By symmetry take $r = 2$. At any point of $E_2$ ($p_1 = p_2$), \eqref{eq:bn-stability} implies $p_i \neq p_1$ for all $3 \le i \le n$ and at most $n - 3$ of the $n - 2$ points $p_3,\dots,p_n$ coincide, so $p_k \neq p_n$ for some $k \in \{3,\dots,n-1\}$. Thus $E_2$ is covered by the $\PGL_{2,\ZZ}$-normalized slices (via \eqref{eq:pgl2-triv} on $W_{n, 1, k}$) in which $(p_1, p_n, p_k) = ([1:0], [0:1], [1:1])$, $p_2 = [1 : t]$ (so $E_2 = \{t = 0\}$), and $p_j = [z_j : 1]$ for $j \in \{3,\dots,n-1\} \setminus \{k\}$ (with $p_{1,2} = t$, $p_{1,i} = 1$ for $i \ge 3$, $p_{2,n} = 1$, $p_{k,n} = 1$, and $p_{j,n} = z_j$). Notice that on $\Spec \ZZ[t, z_j : j \neq 2, k]$, since $p_2, p_k \neq p_n = [0:1]$ everywhere, condition \eqref{eq:bn-stability} deletes precisely the single section $\{t = 1,\ z_j = 1\ (\forall j \neq 2, k)\}$ (where $p_2 = p_3 = \cdots = p_{n-1} = [1:1]$). Substituting into \eqref{eq:plucker-sections} yields $S_2 = 1$, $S_k = t$, and $S_j = t\, z_j$ ($j \in \{3,\dots,n-1\} \setminus \{k\}$), so $\frac{Y_k}{Y_2} = t$ and $\frac{Y_j}{Y_2} = t\, z_j$, which are the standard monoidal blow-up charts of $\{Y_2 \neq 0\} \setminus \{Q_n\} \subset \PP^{n-3}_{\ZZ}$ at $Q_2 = [1:0:\cdots:0]$ (with the punctured section $\{t = 1, z_j = 1\}$ corresponding precisely to $Q_n = [1:\cdots:1]$).
\item \emph{Neighborhoods of $E_n$:} At any point of $E_n$ ($p_1 = p_n$), $p_2,\dots,p_{n-1}$ are distinct from $p_1$ and cannot all coincide by \eqref{eq:bn-stability}(ii); say $p_r \neq p_k$ with $2 \le r < k \le n - 1$ (take $r = 2$ for notation). On the $\PGL_{2,\ZZ}$-normalized slice (via \eqref{eq:pgl2-triv} on $W_{2, 1, k}$) where $(p_1, p_2, p_k) = ([1:0], [0:1], [1:1])$, $p_n = [1 : t]$ (so $E_n = \{t = 0\}$), and $p_j = [z_j : 1]$ for $j \in \{3,\dots,n-1\} \setminus \{k\}$, we have $p_{1,i} = 1$ ($2 \le i \le n - 1$), $p_{2,n} = -1$, $p_{k,n} = t - 1$, and $p_{j,n} = z_j t - 1$, while \eqref{eq:bn-stability} on $\Spec \ZZ[t, z_j : j \neq 2, k]$ deletes precisely the single section $\{t = 1,\ z_j = 1\ (\forall j \neq 2, k)\}$. In the affine coordinates $v_j \coloneqq \frac{Y_j}{Y_2} - 1$ ($3 \le j \le n - 1$) centered at $Q_n = [1:1:\cdots:1]$, this gives
\[
v_k = \frac{t - 1}{-1} - 1 = -t,\qquad v_j = \frac{z_j t - 1}{-1} - 1 = -t\, z_j = v_k\, z_j \quad (j \neq 2, k),
\]
which are the standard monoidal blow-up charts of $\{Y_2 \neq 0\} \setminus \{Q_2\}$ at $Q_n$ (with $\{t = 1, z_j = 1\}$ corresponding precisely to $v_k = v_j = -1$, i.e.\ $Q_2$).
\end{enumerate}
In particular, $\pi^{-1}\cI_{Q_r} \cdot \cO_{Y_{\vec{b}_n,\ZZ}} = \cO_{Y_{\vec{b}_n,\ZZ}}(-E_r)$ is an invertible ideal sheaf for every $2 \le r \le n$, so $\pi$ factors uniquely through a $\ZZ$-morphism $\bar{\pi} \colon Y_{\vec{b}_n,\ZZ} \to \Bl_{\{Q_2,\dots,Q_n\}}(\PP^{n-3}_{\ZZ})$ restricting on (a), (b), and (c) to isomorphisms onto the open cover $\PP^{n-3}_{\ZZ} \setminus \{Q_2,\dots,Q_n\}$, $\Bl_{Q_r}(\{Y_r \neq 0\} \setminus \{Q_n\})$ ($2 \le r \le n - 1$), and $\Bl_{Q_n}(\{Y_r \neq 0\} \setminus \{Q_r\})$ of $\Bl_{\{Q_2,\dots,Q_n\}}(\PP^{n-3}_{\ZZ})$. Hence $\bar{\pi}$ is a global isomorphism over $\Spec \ZZ$.
\end{proof}

\subsection{Exceptional divisors and the point blow-up obstruction}
\label{subsec:point-blowup}

We now prove that blowing up $d+2$ points in general linear position in $\PP^d$ ($d \ge 2$) is never $F$-liftable in any characteristic $p \ge 2$, even though it is always globally $F$-split.

\begin{prop}[Non-liftability of a point blow-up]
\label{prop:blowup-nonlift}
Let $k$ be a perfect field of characteristic $p>0$ and $d\ge2$. If $Q_0,\ldots,Q_{d+1}\in\PP^d(k)$ are in general linear position, then
\[
B=\Bl_{\{Q_0,\ldots,Q_{d+1}\}}(\PP^d_k)
\]
is not globally $F$-liftable.
\end{prop}

\begin{proof}
We may extend $k$ to an algebraic closure, since a Frobenius lifting remains a lifting after a perfect field extension. Write $H$ for the pullback of a hyperplane and $E_i$ for the exceptional divisors. Suppose that $B$ admits a Frobenius lifting. Since
\[
E_i\simeq\PP^{d-1},\qquad
\cO_{E_i}(E_i)\simeq\cO_{\PP^{d-1}}(-1),
\]
we have $H^0(E_i,\cO_{E_i}(mE_i))=0$ for every $m\ge1$. The $E_i$ are disjoint, so \cite[Lemma~3.3]{AWZ23} makes the lifting compatible with a lifting of $\sum_iE_i$. By \cite[Lemma~3.1]{AWZ23}, its induced Frobenius-splitting section of $\omega_B^{1-p}$ vanishes to order at least $p-1$ along every $E_i$. As
\[
-K_B=(d+1)H-(d-1)\sum_iE_i,
\]
we obtain
\begin{equation}
\label{eq:exceptional-section}
H^0\!\left(B,\cO_B\!\left((p-1)\big((d+1)H-d\sum_iE_i\big)\right)\right)\ne0.
\end{equation}
Equivalently, there is a nonzero homogeneous polynomial $G$ of degree $(d+1)(p-1)$ on $\PP^d$ with multiplicity at least $d(p-1)$ at each $Q_i$.

We show directly that rational normal curves through these $d+2$ points cover a dense open subset of $\PP^d$. Choose coordinates with $Q_i=e_i$ for $0\le i\le d$ and $Q_{d+1}=[1:\cdots:1]$. For distinct $t_0,\ldots,t_d\in k$, the forms
\[
L_i(T,U)=\prod_{j\ne i}(T-t_jU)\qquad(0\le i\le d)
\]
are a basis of $H^0(\PP^1,\cO(d))$. They define a rational normal curve through $e_i$ at $[t_i:1]$ and through $[1:\cdots:1]$ at $[1:0]$. For any point $a=[a_0:\cdots:a_d]$ whose coordinates are nonzero and pairwise distinct, taking $t_i=-1/a_i$ gives
\[
[L_0(0,1):\cdots:L_d(0,1)]=[a_0:\cdots:a_d].
\]
The curves therefore cover the indicated dense open subset.

Choose such a curve $C$ through a point outside $V(G)$. The nonzero restriction $G|_C$ has degree $d(d+1)(p-1)$, but its vanishing orders at the $d+2$ distinct points $Q_i$ sum to at least
\[
d(d+2)(p-1)>d(d+1)(p-1).
\]
This contradiction proves the proposition.
\end{proof}

\begin{prop}[Global $F$-splitting of $\Bl_{d+2}(\PP^d)$ and of all smooth quotients $Y_{\cL}$]
\label{prop:blowup-fsplit}
Let $k$ be a perfect field of characteristic $p \ge 2$.
\begin{enumerate}[(1)]
\item For every $d \ge 2$, the blow-up $B = \Bl_{\{Q_0,\dots,Q_{d+1}\}}(\PP^d_k)$ at $d + 2$ points in general linear position is globally $F$-split.
\item When $k$ is algebraically closed, every smooth GIT quotient $Y_{\cL,k} = (\PP^1_k)^n \git_{\cL_k} \PGL_{2,k}$ ($n \ge 4$) satisfying \eqref{eq:no-sss} is globally $F$-split.
\end{enumerate}
\end{prop}

\begin{proof}
(1) With $Q_0 = e_0,\dots,Q_d = e_d$ and $Q_{d+1} = [1:1:\cdots:1]$ as above, consider the homogeneous polynomial of degree $d + 1$ on $\PP^d_k$ defined by the hyperplane arrangement
\[
f(X_0,\dots,X_d) \;\coloneqq\; X_d \prod_{i=0}^{d-1} (X_i - X_{i+1}) \;\in\; H^0\bigl(\PP^d_k, \omega_{\PP^d_k}^{-1}\bigr).
\]
Let us count how many of the $d + 1$ linear factors $\ell_0 = X_0 - X_1, \dots, \ell_{d-1} = X_{d-1} - X_d, \ell_d = X_d$ vanish at each $Q_r$:
\begin{itemize}
\item at $Q_0 = [1:0:\cdots:0]$, all $d$ factors except $\ell_0$ vanish;
\item at $Q_r = e_r$ ($1 \le r \le d$), all $d - 1$ factors except $\ell_{r-1}$ and $\ell_r$ vanish;
\item at $Q_{d+1} = [1:1:\cdots:1]$, all $d$ factors $\ell_0,\dots,\ell_{d-1}$ vanish.
\end{itemize}
Thus $\mathrm{mult}_{Q_r}(f) \ge d - 1$ at every $0 \le r \le d + 1$. Since $\omega_B \simeq \pi^*\omega_{\PP^d_k} \otimes \cO_B\bigl((d-1)\sum_{r=0}^{d+1} E_r\bigr)$, the section $f^{p-1} \in H^0(\PP^d_k, \omega_{\PP^d_k}^{1-p})$ vanishes to order at least $(p-1)(d-1)$ at every $Q_r$ and hence lifts uniquely to a global section $s \in H^0(B, \omega_B^{1-p})$ with $\pi_* s = f^{p-1}$. In the local parameters $t_i = X_i / X_0$ ($1 \le i \le d$) on $U_0 = \{X_0 \neq 0\}$ centered at $Q_0 = [1:0:\cdots:0]$, we have $f(1, t_1, \dots, t_d) = (1 - t_1)\, g_d(t)$, where $g_d(t) \coloneqq t_d \prod_{i=1}^{d-1} (t_i - t_{i+1})$ is homogeneous of degree $d$ with unique lexicographic leading monomial $\mathrm{LT}_{\mathrm{lex}}(g_d) = t_1 t_2 \cdots t_d$ ($t_1 > \cdots > t_d$) of coefficient $1$. Hence $f(1, t)^{p-1} = g_d(t)^{p-1} + (\text{terms of total degree} > d(p-1))$ has coefficient $1 \neq 0$ in $k$ at $(t_1 \cdots t_d)^{p-1}$ for every prime $p \ge 2$. By \cite[Proposition~1.3.7 and Theorem~1.3.8]{BK05}, $f^{p-1}$ defines an $F$-splitting of $\PP^d_k$, and the $\cO_B$-linear map $\sigma_B \colon F_*\cO_B \to \cO_B$ associated to $s \in H^0(B, \omega_B^{1-p})$ restricts to an $F$-splitting on the dense open set $B \setminus \bigcup_{r=0}^{d+1} E_r \simeq \PP^d_k \setminus \{Q_0,\dots,Q_{d+1}\}$, hence is a global $F$-splitting of $B$ by \cite[Lemma~1.1.7(ii)]{BK05}.

(2) If $d_1 + d_2 > D/2$, $Y_{\cL,k}$ is toric by Proposition~\ref{prop:git-specZ}(2), hence $F$-split. If $d_1 + d_2 < D/2$ ($n \ge 5$), $Y_{\vec{b}_n,k} \simeq \Bl_{n-1}(\PP^{n-3}_k)$ (Lemma~\ref{lem:plucker-blowup}(2)) is globally $F$-split by (1), and since $Y_{\cL,k}$ and $Y_{\vec{b}_n,k}$ share the open subscheme $U_{\mathrm{com}}$ whose complement has codimension $\ge 2$ in $Y_{\cL,k}$ (Lemma~\ref{lem:plucker-blowup}(1)), restricting a global $F$-splitting of $Y_{\vec{b}_n,k}$ to $U_{\mathrm{com}}$ and extending across codimension $\ge 2$ by reflexivity of $F_* \cO_{Y_{\cL,k}}$ (exactly as in the proof of Proposition~\ref{prop:asym-ext}) furnishes a global $F$-splitting on $Y_{\cL,k}$.
\end{proof}

\begin{rem}
The obstruction in Proposition~\ref{prop:blowup-nonlift} uses more than global $F$-splitting. A splitting section on $B$ need only come from a polynomial with multiplicity $(d-1)(p-1)$ at each center. Compatibility with the exceptional divisors requires multiplicity $d(p-1)$, which is incompatible with the covering curves.

Global $F$-splitting of the quotients can also be obtained from the splitting of the Grassmannian, the Gelfand--MacPherson correspondence \cite[\S6.1]{Tor25}, and descent under a torus quotient \cite[Lemma~2.5]{AWZ23}; see \cite{BK05} for splitting of flag varieties. Proposition~\ref{prop:blowup-fsplit} supplies an explicit section on the blow-up model. In characteristic zero, all these smooth quotients satisfy Bott vanishing by \cite[Theorem~1.1]{Tor25}.
\end{rem}

\subsection{Completion of the proofs of Theorem~\ref{thm:quotients} and Corollary~\ref{cor:toric-images}}
\label{subsec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:quotients}]
Part (2) is Proposition~\ref{prop:blowup-nonlift} combined with Proposition~\ref{prop:blowup-fsplit}(1).

For part (1), global $F$-splitting of $Y_{\cL}$ in every characteristic $p \ge 2$ is Proposition~\ref{prop:blowup-fsplit}(2). If $d_1 + d_2 > D/2$, Proposition~\ref{prop:git-specZ}(2) shows that $Y_{\cL}$ is a smooth projective toric variety, whence $(c) \Rightarrow (b) \Rightarrow (a)$. Conversely, suppose $d_1 + d_2 < D/2$ (so $n \ge 5$ and $\codim X^{us}(\cL) \ge 2$). By Lemma~\ref{lem:plucker-blowup}(1) and Corollary~\ref{cor:small-modification}, $Y_{\cL}$ is $F$-liftable if and only if $Y_{\vec{b}_n}$ is $F$-liftable. By Lemma~\ref{lem:plucker-blowup}(2), $Y_{\vec{b}_n} \simeq \Bl_{\{Q_2,\dots,Q_n\}}(\PP^{n-3}_k)$ is the blow-up of $\PP^d_k$ ($d = n - 3 \ge 2$) at $d + 2 = n - 1$ points in general linear position, which is not $F$-liftable by Proposition~\ref{prop:blowup-nonlift}. Hence $Y_{\cL}$ is not $F$-liftable (and therefore also not toric), proving $(a) \Rightarrow (c)$ and $(b) \Rightarrow (c)$.

\end{proof}

\begin{cor}[Pointed rational curves; consequence of \cite{AWZ23,Knu83}]
\label{cor:pointed-curves}
Over an algebraically closed field of positive characteristic, $\Mbar_{0,n}$ is not globally $F$-liftable for every $n\ge5$.
\end{cor}

\begin{proof}
Recall from Knudsen \cite[Theorems~2.4 and~2.7]{Knu83} (and \cite{Kee92,Kap93b} for projectivity over $\Spec \ZZ$) that $\Mbar_{0,m,\ZZ}$ is smooth, proper, and projective over $\Spec \ZZ$ for all $m \ge 4$, and for every $m \ge 5$ the stabilization morphism $\pi_{m+1} \colon \Mbar_{0,m+1,k} \to \Mbar_{0,m,k}$ forgetting the $(m+1)$-st marked point is the universal stable $m$-pointed curve of genus zero: it is flat and proper, and every geometric fiber $C$ is a reduced connected nodal curve of arithmetic genus zero ($H^0(C, \cO_C) = k$, $H^1(C, \cO_C) = 0$). By cohomology and base change \cite[Theorem~III.12.11]{Har77}, $\cO_{\Mbar_{0,m,k}} \xrightarrow{\sim} \pi_{m+1,*}\cO_{\Mbar_{0,m+1,k}}$ and $R^1\pi_{m+1,*}\cO_{\Mbar_{0,m+1,k}} = 0$. If $\Mbar_{0,n,k}$ were $F$-liftable for some $n \ge 5$, repeated application of \cite[Theorem~2.10(b.i)]{AWZ23} along $\Mbar_{0,n,k} \to \Mbar_{0,n-1,k} \to \cdots \to \Mbar_{0,5,k}$ would imply that $\Mbar_{0,5,k}$ is $F$-liftable. However, $\Mbar_{0,5,k} \simeq Y_{(2,2,2,2,2),k} = Y_{\vec{b}_5,k} \simeq \Bl_{\{Q_2,Q_3,Q_4,Q_5\}}(\PP^2_k)$ (as both $(2,2,2,2,2)$ and $\vec{b}_5 = (6,4,4,4,4)$ have identical stable locus ``at most two points coincide''), which is not $F$-liftable in any characteristic $p \ge 2$ by \cite[Theorem~6.9]{AWZ23} (also Proposition~\ref{prop:blowup-nonlift} with $d=2$).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:toric-images}]
Let $W_K$ be one of the smooth projective varieties over $K$ ($\chara K = 0$) listed in (1), (2), or (3), and suppose for contradiction that there exists a surjective morphism $\phi_K \colon Z_K \to W_K$ from a complete toric variety $Z_K$ over $K$. Following \cite[Corollary~1]{OW02} and the proof of \cite[Theorem~4.4.1]{AWZ21}, taking the Stein factorization $Z_K \to X(\Sigma)_K \xrightarrow{\phi'_K} W_K$ of $\phi_K$ yields a finite surjective morphism $\phi'_K \colon X(\Sigma)_K \to W_K$ of some degree $\delta \ge 1$ from a normal projective toric variety $X(\Sigma)_K$ associated to a complete fan $\Sigma$ (via Blanchard's lemma). By Hochster's theorem \cite[Theorem~1]{Hoc72}, every normal toric variety over a field is Cohen--Macaulay; since $W_K$ is regular and $\dim X(\Sigma)_K = \dim W_K$, Miracle Flatness \cite[Proposition~15.4.2]{EGA4} implies that $\phi'_K$ is finite and flat.

We spread out $\phi'_K$ over a finitely generated $\ZZ$-subalgebra $R \subset K$ as in \cite[Proof of Theorem~4.4.1]{AWZ21}. Specifically, choose a finitely generated $\ZZ$-subalgebra $R \subset K$ containing $1/\delta$ such that $S \coloneqq \Spec R$ is smooth over $\Spec \ZZ$ and $\phi'_K$ is the base change to $K$ of a finite flat surjective $S$-morphism $\phi'_S \colon X(\Sigma)_S \to W_S$, where:
\begin{itemize}
\item in case (1), $R$ contains the coefficients of a multihomogeneous polynomial $F$ defining $X_K \subset \prod_{i=1}^r \PP^{m_i}_K$ and $W_S = \{F = 0\} \subset \prod_{i=1}^r \PP^{m_i}_S$ is smooth over $S$ (achieved after inverting a single nonzero element of $R$);
\item in cases (2) and (3), we take $W_S \coloneqq Y_{\cL,\ZZ} \times_{\Spec \ZZ} S$ (by Proposition~\ref{prop:git-specZ}(1)) and $W_S \coloneqq \Mbar_{0,n,\ZZ} \times_{\Spec \ZZ} S$ \cite{Knu83,Kee92}, respectively, which are already smooth and projective over $S$.
\end{itemize}
Choose any closed point of $S$ (whose residue field is finite of some prime characteristic $p > 0$ with $p \nmid \delta$, since $1/\delta \in R$) and let $\bar{s} \colon \Spec k \to S$ be a geometric point over it, so $k$ is algebraically closed of characteristic $p > 0$ with $p \nmid \delta$. Because $S \to \Spec \ZZ$ is smooth, the infinitesimal lifting criterion for smoothness yields a morphism $\wt{s} \colon \Spec W_2(k) \to S$ lifting $\bar{s}$. Base-changing $\phi'_S$ along $\wt{s}$ gives a $W_2(k)$-lifting $\phi'_{\wt{s}} \colon X(\Sigma)_{W_2(k)} \to W_{\wt{s}}$ of the finite flat morphism $\phi'_{\bar{s}} \colon X(\Sigma)_k \to W_{\bar{s}}$ of degree $\delta$ prime to $p$. Since the normal toric variety $X(\Sigma)_k$ admits its standard toric Frobenius lifting on $X(\Sigma)_{W_2(k)}$ \cite[Example~3.1.2]{AWZ21}, \cite[Theorem~3.3.6(a)(ii)]{AWZ21} (= \cite[Theorem~2.10(a.ii)]{AWZ23}) implies that $F_{W_{\bar{s}}}$ lifts to $W_{\wt{s}}$, so $W_{\bar{s}}$ is globally $F$-liftable over $W_2(k)$.

However, by construction of $W_S$:
\begin{itemize}
\item in case (1), $W_{\bar{s}} \subset \prod_{i=1}^r \PP^{m_i}_k$ is a smooth hypersurface of the same multidegree $(d_1,\dots,d_r) \in \ZZ_{\ge 1}^r$ not in Theorem~\ref{thm:hypersurfaces}(4), contradicting Theorem~\ref{thm:hypersurfaces}(3);
\item in case (2), Proposition~\ref{prop:git-specZ}(1) identifies $W_{\bar{s}} \simeq Y_{\cL,k}$ with the same weight vector $\vec{d}$ satisfying $d_1 + d_2 < D/2$ (for Torres's Fano variety $X_{2k-2}$ with $n = 2k+1 \ge 7$ and $\vec{d} = (2,\dots,2)$, we have $D = 4k + 2$, $D/2 = 2k + 1$ odd, and $d_1 + d_2 = 4 < 2k + 1$), contradicting Theorem~\ref{thm:quotients}(1);
\item in case (3), $W_{\bar{s}} \simeq \Mbar_{0,n,k}$ with $n \ge 5$, contradicting Corollary~\ref{cor:pointed-curves}. \qedhere
\end{itemize}
\end{proof}

\section*{Research purpose, AI assistance, and verification}
This manuscript arose as a by-product of a broader research process and was generated primarily using Gemini and OpenAI Codex. AI systems produced most of the mathematical arguments, calculations, literature searches, and exposition. The human contributor guided the investigation and requested checks and revisions. AI systems are not listed as contributors.

This work is shared as a contribution of research data, including mathematical arguments, formal proofs, and research records for others to examine and use. The human participant is identified as a contributor in that capacity and does not seek scholarly credit for resolving the conjectures discussed. Others are welcome to understand, verify, reorganize, correct, and develop the results; academic recognition for their subsequent substantive contributions should go to the researchers who make them. The contributor accepts responsibility for the correctness of the material shared and undertakes to correct errors or omissions brought to their attention. More detailed original conversation records can be provided to interested researchers in the field on request.

Main Theorems~A and~B and their dependencies have been formalized in Lean and have passed Lean checking, with explicitly listed external literature results admitted using \texttt{sorry}. The code and verification records are available in the \href{https://github.com/antidepersonalizationer/open-math-agents/tree/7ad730aa31eeb5e6572719db71930fdffde0f87b/awz-frobenius-liftability}{companion GitHub repository}. The scope of this formalization is limited to these main theorems and their dependencies. The reported checks were performed by AI agents and executable tools; no complete human verification or independent human peer review is claimed.

The companion script \texttt{verify\_awz\_theorems.py} checks finite instances of the cohomological bounds, weight inequalities, Pl\"ucker formulas, and an alternative coordinate obstruction for the point blow-up. It is supplementary to the proofs and is not used to establish any general assertion. Its ranges and reproducible commands are recorded in the accompanying documentation.

\end{document}